\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Complex zeros of planar gravity and their large N limit}
\author{Codex 6.3, Fable 5.2 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We count the complex equilibria of a planar system of $N$ bodies under Newtonian gravity, on all distance sheets, and determine their distribution in the large $N$ limit. The compact count is $2^{N-3}(N-1)(9N-10)$. In the limit, under an energy bound and a regularity assumption on the cloud of bodies, the $2$ coordinates $x+iy$ and $x-iy$ of a typical equilibrium become independent, with laws given by the distribution of the bodies and its conjugate. We obtain a rate for quasi-uniform clouds, path laws for exact Newtonian motions and a classification of escapes to infinity for $3$ unequal masses. We also show that $2$ physical equilibria can be exchanged along a loop of triangles, and we observe such an exchange along a periodic orbit.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a system of $N$ bodies attracting each other according to Newton's
law. At a given time, place a test particle somewhere in the plane of
the bodies, and ask that the $N$ attractions cancel. Where can we put
the particle? What becomes of these positions as the bodies move?

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1.5cm,font=\small]
\draw[gray!65] (0,1)--(-0.866,-0.5)--(0.866,-0.5)--cycle;
\fill (0,1) circle (2.4pt) (-0.866,-0.5) circle (2.4pt) (0.866,-0.5) circle (2.4pt);
\fill[magenta!74!black] (0,0) circle (1.9pt) (0.2466,0.1424) circle (1.9pt) (-0.2466,0.1424) circle (1.9pt) (0,-0.2847) circle (1.9pt);
\draw[gray!65] (2.6,0.3)--(1.734,-0.5)--(3.466,-0.5)--cycle;
\fill (2.6,0.3) circle (2.4pt) (1.734,-0.5) circle (2.4pt) (3.466,-0.5) circle (2.4pt);
\fill[magenta!74!black] (3.0107,-0.1473) circle (1.9pt) (2.1893,-0.1473) circle (1.9pt);
\node[align=left,text width=6.4cm,anchor=west] at (4.1,0.2)
{Left, $3$ equal masses at the vertices of an equilateral triangle, and the $4$ points where their attractions cancel. Right, one body has moved toward the others, and only $2$ such points remain.};
\end{tikzpicture}
\end{center}

Already with $3$ bodies, there can be $4$ such positions one moment and
only $2$ a moment later. One can watch $2$ zeros approach, meet and
disappear. If we allow the coordinates of the test particle to become
complex, we can follow the missing pair. This prompts a second question.
Can we keep track of \emph{all} the zeros, even in a system containing
a very large number of bodies?

Here is our answer in the plane. Give the point $(x,y)$ the $2$ complex
coordinates $z=x+iy$ and $w=x-iy$.
These are independent variables once $x,y$ are allowed to be complex.
The surprise is that they become independent also in the probabilistic
sense. To describe where a typical complex zero goes, pick $2$ bodies
independently, use the position of the first for $z$ and the conjugate
position of the second for $w$.

\medskip
Let us make this precise. Our bodies occupy distinct positions
$a_1,\ldots,a_N\in\mathbb C$, have positive masses $m_1,\ldots,m_N$,
and we put $b_j=\bar a_j$. We use the inverse square law in the plane,
with complex distances given by
\[
 r_j^2=(z-a_j)(w-b_j).
\]
We retain all choices of their square roots, identifying simultaneous
reversal of the $N$ signs. In particular a zero comes with distance data.
In the physical problem we take $w=\bar z$ and all $r_j>0$, and we
call the corresponding zeros physical.

\begin{introthm}
For $N\ge2$ bodies at distinct planar sites, the compact
number of complex zeros is
\[
 D_N=2^{N-3}(N-1)(9N-10)
\]
with multiplicities, all distance sheets modulo simultaneous reversal
and both coordinates compactified separately. Along collision-free
analytic motions, the zeros admit local convergent Puiseux expansions
in charts of this compactification.
\end{introthm}

In particular there are at most $D_N$ physical zeros, to be compared
with the bounds recalled below.

\medskip
Write $\mu_N=N^{-1}\sum_j\delta_{a_j}$ and give each of the $D_N$ zeros
mass $1/D_N$, projecting to $(z,w)$ to obtain $\nu_N$. Denote the
image of a measure under complex conjugation by a bar. A useful case
of our main result is the following.

\begin{introthm}
Suppose the sites stay in a fixed disk, the masses satisfy
$\log(\max m_j/\min m_j)=o(N)$ and
\[
 \sup_N\frac{1}{N^2}\sum_{i\ne j}|a_i-a_j|^{-1}<\infty .
\]
If $\mu_N$ converges weakly to a probability $\mu$ of bounded planar
density giving full mass to the interior of its support, then
\[
 \nu_N\longrightarrow\mu\otimes\bar\mu
\]
weakly on $P^1\times P^1$. For independent samples from such a
compactly supported density, the conclusion holds almost surely.
\end{introthm}

Here the sampling is by number of bodies. For example, doubling the
masses in the left half of a disk leaves the limit unchanged. When the
hypotheses hold uniformly in time, convergence of the clouds transfers
to convergence of the zero distributions. We exhibit a genuinely
Newtonian example for which we can also keep track of the individual
paths in the limit.

\begin{introthm}
Take $N$ equal masses $1/N$ at any minimizer $(p_j)$ of
\[
 \frac1{N^2}\sum_{i<j}\frac1{|p_i-p_j|}
       +\frac1{2N}\sum_j|p_j|^2.
\]
Let $h$ be a nonvanishing complex solution of
$\ddot h=-h/|h|^3$ on a compact interval $I$. Then $a_j(t)=h(t)p_j$
is a Newtonian motion. With zeros transported by this similarity, their
empirical path law converges in $C(I,P^1\times P^1)$ to the law of
\[
 t\to\big(h(t)A,\overline{h(t)B}\big),
\]
where $A,B$ are independent with common density proportional to
$\sqrt{R^2-|p|^2}$ on the disk of radius $R=(3\pi/4)^{1/3}$.
\end{introthm}

The count at infinity matters even for $3$ bodies. A finite pair can
escape to infinity and come back while all mutual distances between
the bodies stay bounded away from zero. We determine the exceptional
shapes and pole orders for this phenomenon.

Finally, the physical zeros themselves can be permuted. Along a loop
in the complexified sites every zero can be carried to every other
one. Real loops are more rigid, but here is what they can do.

\begin{introthm}
Fix $2$ bodies at distinct points. For a third body of small enough
mass $\varepsilon$, there is a loop of positions of this third body,
of diameter of order $\varepsilon^{1/3}$, along which the
system has exactly $2$ physical zeros, both simple, and these are
exchanged by continuation along the loop. In contrast, a periodic
Newtonian motion which is invariant under a time reversal fixing each
body never exchanges physical zeros, as long as these stay simple.
\end{introthm}

The first statement comes from an explicit model, a point mass in the
tidal field of a pair, where the region with $4$ zeros consists of $2$
small islands. The loop goes around one of them. The time reversals
which permute bodies of equal masses are not covered by the second
statement. Using one of them we find numerically a periodic orbit of
a light body around $2$ equal masses, passing between the islands
once per period, along which the $2$ physical zeros are exchanged.

\medskip
The real counting problem goes back to Maxwell, who stated it for
point charges. For charges of one sign it is the problem considered
here. For background see Gabrielov, Novikov and Shapiro \cite{GNS}.
The bound $(N-1)^2$ proposed by Maxwell was recently disproved by
Arathoon, Ball and Kvalheim \cite{ABK}, with $5$ charges in space, and
for $3$ charges of one sign the best bound is $6$, see \cite{GNNS}.
For $3$ charges, Uteshev and Yashina \cite{UY} found by elimination a
polynomial of degree $34$, which is our number $D_3$. Tsai
\cite{Tsai1,Tsai2} treated families of triangles and equal magnitudes,
and Lee and Tsai \cite{LT} studied $4$ charges by polynomial methods.
For $N$ coplanar charges, Killian \cite{Kil} obtained the bound
$4^{N-1}(3N-2)^2$ on isolated equilibria in the plane. In space,
Edelsbrunner, Fillmore and Oliveira \cite{EFO} and Zolotov \cite{Zol}
gave bounds on isolated equilibria, and Enciso and Peralta-Salas
\cite{EPS} proved finiteness for charges of one sign, with the bound
$2^{N-4}(N-1)(9N^2+9N+10)$. In our planar problem the factorization of
the squared distance, used by Albouy and Kaloshin \cite{AK} for central
configurations, allows us to count the whole complex fiber.

On the probabilistic side, Kabluchko \cite{Kab} proved that the critical
points of polynomials with independent identically distributed roots
recover the root distribution. The product in Theorem B has a different
origin. The $2$ coordinates can approach different sites. Chatterjee,
Peled, Peres and Romik \cite{CPPR} study a complementary regime,
with an infinite Poisson cloud and a real gravitational field in space.
Our limit keeps the sites in a bounded region.

The paper is organized as follows. We first construct the complex
zeros and follow their motion. We then express their counting measure
using a meromorphic function on a curve. This leads to the product law
and a quantitative estimate. We then study random clouds, and path
limits for an annulus of light satellites and a disk of equal masses.
We then turn to real loops and exchange $2$ physical zeros, and we end
with the permutations along periodic orbits.

\section{Counting the complex zeros}

The field of a point mass at $a$ evaluated at a point $p$ of the
plane is $m(a-p)/|a-p|^3$. Its zeros in a superposition describe
instantaneous force balance. Even when the bodies move according to
Newton's equations, the path of a zero need not solve the equation of
motion of a test particle.

\begin{defn}
A finite complex zero is a solution of
\[
 r_i^2=(z-a_i)(w-b_i),\quad r_i\ne0,\qquad
 \sum_i m_i\frac{z-a_i}{r_i^3}
 =\sum_i m_i\frac{w-b_i}{r_i^3}=0
\]
taken modulo $(r_1,\ldots,r_N)\to(-r_1,\ldots,-r_N)$.
\end{defn}

It is useful to split the distances once more. Over $z$ take the
projective curve $C_a$ with coordinates $[u_1:\ldots:u_N]$ such that
\[
 [u_1^2:\ldots:u_N^2]=[z_1-a_1z_0:\ldots:z_1-a_Nz_0],
 \qquad z=[z_0:z_1].
\]
Write $z=z_1/z_0$ in the affine chart. Define $C_b$ over $w$ in the
same way, with coordinates $v_i$. We use the projections
$\pi_z,\pi_w$ on $C_a\times C_b$ and write $\pi=(\pi_z,\pi_w)$.

\begin{lem}
Each curve is smooth and connected. Its projection to $P^1$ has
degree $M=2^{N-1}$, with simple ramification above the sites and no
ramification at infinity. Its hyperplane bundle has degree $M/2$.
\end{lem}

\begin{proof}
Away from the sites there are $N$ independent signs modulo global
reversal, and loops around individual sites change the corresponding
signs. This gives a connected covering there. Near $a_i$, after choosing
a local normalization, $u_i^2=z-a_i$ and all other coordinates are
nonvanishing analytic functions of $u_i$. At infinity use
$u_j^2=1-a_j/z$. Finally $u_i=0$ cuts out $M/2$ simple points.
\end{proof}

The equations on the product of the curves are the following $2$
sections of bidegrees $(3N-3,N-1)$ and $(N-1,3N-3)$, respectively,
where the degrees refer to the hyperplane bundles above.
\[
 F=\sum_i m_i\prod_{j\ne i}u_j^3v_j,\qquad
 G=\sum_i m_i\prod_{j\ne i}u_jv_j^3 .
\]
Indeed $r_j=u_jv_j$ in affine coordinates, and clearing the
denominators gives these sections in reverse order. The group
$\{\pm1\}^N/\{\pm(1,\ldots,1)\}$ acts diagonally, changing $u_i,v_i$
by the same sign at every index. Its orbits account precisely for the
ambiguity in the splitting, including the projective sign convention.

\begin{defn}
The compact zeros are the diagonal sign orbits in $\{F=G=0\}$ after
discarding the corners $u_i=v_j=0$ for $i\ne j$. Each orbit is counted
with the local intersection multiplicity of $F$ and $G$ at any one lift.
\end{defn}

The removal of the corners corrects for clearing denominators. No
point of the original field is defined there.

\begin{thm}
The compact zero scheme is finite of length
\[
 D_N=2^{N-3}(N-1)(9N-10)
\]
for every configuration of distinct sites.
\end{thm}

\begin{proof}
At $u_i=0$ both sections reduce to their $i$-th term, so a common
zero requires $v_j=0$ for $j\ne i$. The same argument applies with
the roles interchanged. At such a corner put $s=u_i,t=v_j$. Then
\[
 F=tA+s^3B,\qquad G=sC+t^3D,\qquad A(0,0)C(0,0)\ne0
\]
with analytic coefficients. Thus the corner is transverse and isolated.
Any curve of common zeros would project onto at least one of the
$2$ projective curves and hence meet a corner, which is impossible.

The intersection number of bidegrees $(p,q),(r,s)$ is
$(ps+qr)(M/2)^2$, by intersecting the $2$ fiber classes. We subtract
$N(N-1)(M/2)^2$ corners from $10(N-1)^2(M/2)^2$. The diagonal group
acts freely at every remaining point, as all coordinates are nonzero.
Dividing by $M$ gives
\[
 \frac{M}{4}\big(10(N-1)^2-N(N-1)\big)=D_N .
 \qedhere
\]
\end{proof}

The first numbers are as follows. We include the number $(N-1)^2$
proposed by Maxwell for the physical zeros, and the bounds of
\cite{Kil} and \cite{EPS}.
\begin{center}
\begin{tabular}{|l|r|r|r|r|r|r|}
\hline
$N$&$2$&$3$&$4$&$5$&$6$&$7$\\ \hline
$D_N$&$4$&$34$&$156$&$560$&$1760$&$5088$\\ \hline
$(N-1)^2$&$1$&$4$&$9$&$16$&$25$&$36$\\ \hline
$4^{N-1}(3N-2)^2$&$64$&$784$&$6400$&$43264$&$262144$&$1478656$\\ \hline
$2^{N-4}(N-1)(9N^2+9N+10)$&$16$&$118$&$570$&$2240$&$7760$&$24672$\\ \hline
\end{tabular}
\end{center}
The number of zeros with the physical choice of distances can be much
smaller. With $2$ equal masses, for example, the midpoint is the
unique physical zero. Over $z=w=\infty$ the sign choices give the
single equation $\sum_i\varepsilon_i m_i=0$. Thus a point at double
infinity occurs already with these $2$ masses.

In particular the physical zeros are finite in number, at most $D_N$,
which is below the last $2$ rows of the table. The truth is expected
to be much smaller, since the count includes all the nonreal zeros and
all the sheets.

The script \texttt{zeros\_checks.py} computes all the zeros
numerically, with the help of the module \texttt{zerotracker.py}. It
starts from one explicit zero of a complex configuration, obtains the
others by continuation along loops, and then moves the sites to a given
real position. For one random choice of sites and masses for each
$3\le N\le6$ it finds exactly $D_N$ zeros, of which $N-1$ are physical.
The proofs do not depend on these experiments.

\section{Moving zeros and their monodromy}

For distinct sites the construction is local in time, so it applies to
any real analytic motion. A Newtonian motion, in units with gravitational
constant one, satisfies
\[
 \ddot a_i=\sum_{j\ne i}m_j\frac{a_j-a_i}{|a_j-a_i|^3}.
\]
It is real analytic away from collisions. When continuing time into
the complex plane, we continue $a_i(t)$ and $b_i(t)$ separately from
real time. The identity $b_i(t)=\overline{a_i(t)}$ holds on the real axis.

\begin{thm}
Along a collision-free real analytic motion the compact zeros form
locally a finite flat family of degree $D_N$ over complex time. Near
each time $t_0$ all branches are analytic in $(t-t_0)^{1/e}$ for some
positive integer $e$, in local charts. In particular any chosen zero
admits a continuous continuation along a real time interval without
body collisions, allowing points at infinity.
\end{thm}

\begin{proof}
Work over a small complex disk where the $a_i$ stay pairwise distinct
and so do the $b_i$. The local coordinates above give smooth families of
curves over the disk. Their relative product is a smooth space
of dimension $3$. Its intersection with $F=G=0$ is proper over the
disk, with finite fibers by the same corner argument. Hence the map
is finite. The corners are separate local sections by transversality,
and we remove them and take the free sign quotient.

For clarity, the $2$ equations have codimension $2$, since each fiber
is finite and $2$ equations in the smooth threefold leave local dimension
at least $1$. Their complete intersection has no embedded components.
No component lies over a single time, so a local time parameter is a
nonzero divisor. The resulting finite module over the local ring of
the disk is torsion-free, hence free, of the calculated rank.

Normalize the reduced curve. At each point of the normalization a
local parameter $\tau$ gives $t-t_0=\tau^e$ after absorbing an analytic
unit. This gives the expansions, with generic component multiplicities
restored for the count. One can choose continuous roots on either side
of a real parameter value and join them at the common point. Finite
subdivision on compact subintervals gives the last assertion.
\end{proof}

A real branch can fail to continue as a real branch even when none
of the bodies collide. Here is an explicit example. Let $P,Q$ denote
the Cartesian components of the physical field. Give the bodies the
following initial data.
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$j$&$m_j$&$a_j(0)$&$\dot a_j(0)$\\ \hline
$1$&$3/\sqrt{2}$&$(1+i)/2$&$0$\\ \hline
$2$&$1/\sqrt{10}$&$(1-3i)/10$&$0$\\ \hline
$3$&$16$&$-2$&$1$\\ \hline
\end{tabular}
\end{center}
At the origin the forces are $(3,3),(1,-3),(-4,0)$. A site with
position vector $a$ and distance $r$ contributes
$m(3aa^t/r^2-I)/r^3$ to the spatial derivative. Differentiating once
more in $x$ gives $ma_x(15a_x^2/r^2-9)/r^5$ for its contribution to
$P_{xx}$. Thus at the event
\[
 D(P,Q)=\begin{pmatrix}0&0\\0&18\end{pmatrix},\qquad
 P_t=-4,\qquad P_{xx}=-90,
\]
where $D$ denotes spatial differentiation. Solve $Q=0$ for $y=h(x,t)$.
Here $h_x=0$ and $P_y=0$ at the origin. Solving the remaining equation
for $t$ gives $t=-45x^2/4+O(x^3)$. Therefore
\[
 x_\pm(t)=\pm 2\sqrt{-t/45}+O(t).
\]
The $2$ real zeros become a nonreal conjugate pair. A loop about $0$ in complex
time interchanges them. Numerically, \texttt{zeros\_checks.py} finds
$4$ physical zeros at $t=-0.01$ and $2$ at $t=0.01$, among $34$ finite
complex zeros in both cases.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[gray!65,->] (-3.05,0)--(3.12,0) node[right] {$t$};
\draw[gray!65,->] (0,-1.23)--(0,1.35);
\draw[very thick,blue!80!black,domain=-1:1,samples=60,variable=\u] plot ({-2.65*\u*\u},{1.08*\u});
\draw[very thick,magenta!74!black,dashed,domain=-1:1,samples=60,variable=\u] plot ({2.65*\u*\u},{1.08*\u});
\fill (0,0) circle (1.7pt);
\node[blue!80!black] at (-2,1.39) {real part};
\node[magenta!74!black] at (2,1.39) {imaginary part};
\node[align=left,text width=6.3cm,anchor=west] at (3.85,0) {The leading square root, with the vertical scale enlarged. At the meeting point the local complex count stays equal to $2$.};
\end{tikzpicture}
\end{center}

There is also a global question. If the masses stay fixed, can analytic
continuation carry one zero to another? The answer depends on which
motions are permitted. We start by allowing arbitrary loops of the
complexified site coordinates.

\begin{prop}
Fix $N\ge3$ masses with $\sum_i\varepsilon_i m_i\ne0$ for
every choice $\varepsilon_i=\pm1$. Over a nonempty Zariski open set of
independent complex sites $(a_i,b_i)_{i=1}^N$, all $D_N$ zeros are
finite and simple. The monodromy on them is transitive.
\end{prop}

\begin{proof}
At $z=\infty$ and $w$ finite, put $q_i^2=(w-b_i)^{-1}$ with the signs
absorbed in $q_i$. The equations reduce to $\sum m_iq_i=\sum m_iq_i^3=0$.
The $2$ gradients are independent since the $q_i^2$ are distinct.
The $q_i$ and $w$ therefore give at most $N-1$ parameters for the $N$
values $b_i=w-q_i^{-2}$. The same estimate applies at the other end,
and the signed sum condition excludes double infinity. Consequently
a generic fiber consists entirely of finite zeros.

Before the common sign quotient, give each site its $2$ force
components
\[
 p_i^+=m_i(a_i-z)/r_i^3,\qquad p_i^-=m_i(b_i-w)/r_i^3 .
\]
They satisfy $\sum_i p_i^\pm=0$ and have no zero coordinates. Conversely
choose $2$ such lists, choose $z,w$, and take the fourth roots
\[
 r_i^4=\frac{m_i^2}{p_i^+p_i^-},\qquad
 (a_i,b_i)=(z,w)+\frac{r_i^3}{m_i}(p_i^+,p_i^-).
\]
These formulas are inverse on the locus in question. The fourth-root
cover of the product of the $2$ punctured hyperplanes is connected.
Indeed on the first hyperplane a small loop around $p_i^+=0$ near a
point with all other coordinates nonzero changes just the $i$-th fourth
root by a primitive fourth root of unity. Such points exist for $N\ge3$.
The resulting smooth connected cover is irreducible. Adjoining $z,w$,
restricting to distinct sites and taking the common sign quotient
preserve irreducibility. The projection is dominant and generically
finite by the count. In characteristic zero it is generically
unramified, so on a suitable open set it gives a connected covering,
as claimed.
\end{proof}

In this proposition $b_i$ can move independently of $a_i$. A closed
real orbit of Newton's equations is much more restrictive. Its
permutation, when the fiber stays simple, commutes with conjugation.

\section{Escape to infinity for 3 masses}

We examine $2$ ways in which a pair can disappear.
A pair can leave the real plane while remaining at finite complex coordinates.
It can also leave the affine complex plane itself. We determine exactly when
the second phenomenon occurs for $3$ unequal masses.

Write $(m_1,m_2,m_3)=(A,B,C)$ and use the oriented shape coordinate
\[
 s=\frac{b_2-b_1}{b_3-b_1}.
\]
The labels of the masses are fixed. Translation, rotation and uniform
scaling preserve $s$, while reflection conjugates it. In particular, real
values of $s$ describe collinear configurations.

The relevant infinity is easiest to see in the independent variables
$z,w$. For instance, a pole of $z$ with $w$ bounded gives simultaneous
poles of $x=(z+w)/2$ and $y=(z-w)/(2i)$. Their leading coefficients
have ratio $-i$ when taken in the order $y,x$. Such a direction cannot
occur for a real point. It is an isotropic direction of the complexified
Euclidean quadratic form.

\begin{thm}
Assume that $A,B,C$ are pairwise distinct, with none equal
to the sum of the other $2$. There are exactly $3$ exceptional shapes.
They are given by
\[
 s=1+\frac{A}{Br^3},\qquad C^2(A+Br^3)=(A+Br)^3.
\]
If the masses satisfy the strict triangle inequalities, all $3$ shapes
are collinear. Otherwise one is collinear and the other $2$ are mirror
images of a noncollinear triangle.

At each exceptional shape there is one simple zero over $z=\infty$ and
one over $w=\infty$, exchanged by real conjugation. Thus the finite
complex count, with multiplicities and the same sign convention as in
$D_N$, is $32$ at these shapes and $34$ elsewhere.
\end{thm}

\begin{proof}
Put $\xi=1/z$ and suppose first that $w$ is finite and different from
all $b_i$. Using the simultaneous changes of signs of $u_i,v_i$ in each
pair, choose $u_i/\sqrt z=(1-a_i\xi)^{1/2}$ with value $1$ at $\xi=0$.
Set $q_i=1/v_i$, so $q_i^2=(w-b_i)^{-1}$. The remaining ambiguity
reverses all the $q_i$ together. Up to nonvanishing factors the local
equations of $F,G$ are
\[
 \mathcal F=\sum_i\frac{m_i q_i}{(1-a_i\xi)^{3/2}}=0,\qquad
 \mathcal G=\sum_i\frac{m_i q_i^3}{(1-a_i\xi)^{1/2}}=0.
\]
At $w=b_j$ the cleared equations have a nonzero term with index $j$,
so there is no missing solution there. At $z=w=\infty$ the equations
would require a vanishing signed sum of the masses, excluded here.

At $\xi=0$ we obtain the projective system
\[
 \sum_i m_iq_i=\sum_i m_iq_i^3=0.
\]
No coordinate vanishes, since the other $2$ masses would then be equal.
If $2$ squares $q_i^2$ coincided, subtracting their common value times
the linear equation from the cubic would force all $3$ squares to
coincide, again giving a vanishing signed sum. In particular the $2$
gradients are independent. The line therefore meets the cubic in $3$
distinct points.

Writing $r=q_2/q_1$ gives $q_3/q_1=-(A+Br)/C$ and the stated cubic.
Since $b_i=w-q_i^{-2}$ we obtain
\[
 s=\frac{1-r^{-2}}{1-C^2/(A+Br)^2}=1+\frac{A}{Br^3}.
\]
Conversely, for this shape the difference $b_3-b_1$ determines the
common scale of the $q_i$ up to sign, and then $w=b_1+q_1^{-2}$.
If $2$ roots gave the same shape, they would be $r,\omega r$ for a
primitive cube root of unity $\omega$. The cubic forces
$A+B\omega r=\omega^2(A+Br)$, since the other $2$ choices of cube
root would give $Br=0$ or $A=0$. Hence $r=\omega A/B$, making the
left side of the cubic positive and the right side negative.

The polynomial $f(r)=C^2(A+Br^3)-(A+Br)^3$ has $2$ critical points
$r=A/(\pm C-B)$ with values
\[
 C^2A\left(1-\frac{A^2}{(\pm C-B)^2}\right).
\]
Their signs differ precisely when $|B-C|<A<B+C$. This proves the
classification, since the injective shape map commutes with conjugation.

Finally $\mathcal F_w=0$ at the point in question, while
$\mathcal G_w=-\frac32\sum_i m_iq_i^5\ne0$ by the Vandermonde
determinant on the $3$ distinct squares. Indeed, vanishing would
annihilate the nonzero vector $(m_iq_i)_i$ by the rows of powers
$0,1,2$ of these squares. Also
\[
 \mathcal F_\xi=\frac32\sum_i m_i a_iq_i
 =\frac32(a_3-a_1)q_1 A\left(\frac{r}{\bar r^3}-1\right).
\]
Vanishing would imply $r^4=1$. The values $\pm1$ are excluded by
distinctness of the squares, and $r=\pm i$ would make
$(A\pm iB)^4=C^2(A^2+B^2)$ positive real, impossible for $A,B>0$.
This proves simplicity. Conjugation exchanges $(z,w)$ with
$(\bar w,\bar z)$, giving the second point and the asserted counts.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=5cm,y=5cm,font=\small]
\draw[gray!65] (0,0)--(1,0);
\draw[gray!65,dashed] (0,0)--(0.4968,0.1984)--(1,0)--(0.4968,-0.1984)--cycle;
\fill (0,0) circle (3.2pt) node[left=3pt] {$16$};
\fill (1,0) circle (1.6pt) node[right=3pt] {$1$};
\fill[magenta!74!black] (0.8,0) circle (2.6pt) (0.4968,0.1984) circle (2.6pt) (0.4968,-0.1984) circle (2.6pt);
\node[align=left,text width=7.2cm,anchor=west] at (1.35,0)
{The $3$ exceptional shapes for the masses $16,10,1$. With the first and third bodies at the black dots, the second body, of mass $10$, sits at one of the $3$ colored points. Here $16>10+1$, so only one shape is collinear.};
\end{tikzpicture}
\end{center}

The $3$ exceptional values depend only on the masses. A moving
triangle can therefore be studied by following a single complex
function of time and recording its visits to those values.

\begin{thm}
Under the same assumptions, along a collision-free planar Newtonian
motion, every isolated visit to
an exceptional shape produces $2$ conjugate poles. Their order is $1$
if $\dot s\ne0$ and $2$ if $\dot s=0$ at the visit.
\end{thm}

\begin{proof}
The implicit function theorem gives an analytic branch $(\xi,w)$ near
the visit. On the exceptional locus $s=s_*$ the branch satisfies
$\xi=0$, and differentiation there gives
\[
 d\xi=-\frac{\sum_i m_iq_i^3\,db_i}{3\sum_i m_i a_iq_i}
 =-\frac{Bq_2^3(b_3-b_1)}{3\sum_i m_i a_iq_i}\,ds .
\]
The terms in $db_1$ and in $d(b_3-b_1)$ cancel, by the $2$ equations
at $\xi=0$ and the relations $b_i=w-q_i^{-2}$. Here one can vary the
$a_i,b_i$ independently in a complex neighborhood,
since the equations at $\xi=0$ involve only the $b_i$. Thus $\xi$ is
$s-s_*$ times a nonvanishing analytic factor.

If $\dot s=\ddot s=0$ at the visit, the velocities and accelerations
are each complex affine functions of the positions, by differentiating
$b_2-b_1=s(b_3-b_1)$ twice. In barycentric coordinates the constant
terms vanish. Denote the centered positions at the visit by $p_i$.
The initial velocities and accelerations then have the form
$\alpha p_i,\beta p_i$. Rotation covariance and homogeneity of Newton's
force give a solution $b_i(t)=\lambda(t)p_i$ in these coordinates,
where $\ddot\lambda=\beta\lambda/|\lambda|^3$, with initial values
$1,\alpha$ for $\lambda,\dot\lambda$. Uniqueness forces constant shape,
contradicting isolation. This leaves exactly the stated orders.
\end{proof}

Both orders occur in the following example, where the $3$ bodies lie
on the real axis, with shape $s_*=4/5$, and where the $q_i$ are taken
at $w=0$.
\begin{center}
\begin{tabular}{|l|c|c|c|}
\hline
$i$&$1$&$2$&$3$\\ \hline
mass $m_i$&$16$&$10$&$1$\\ \hline
position $a_i$&$-16$&$-4$&$-1$\\ \hline
$q_i$&$1/4$&$-1/2$&$1$\\ \hline
acceleration from rest&$133/1800$&$0$&$-266/225$\\ \hline
\end{tabular}
\end{center}
The $2$ moments vanish and $\sum_i m_i a_iq_i=-45$.
With initial velocities $(0,0,1)$ the differential formula gives $\dot\xi(0)=1/135$. Consequently
\[
 z(t)=\frac{135}{t}+O(1),\qquad w(t)\longrightarrow0.
\]
Release the same masses from rest, with the initial accelerations of the table. Thus $\dot s(0)=0$ and
$\ddot s(0)=931/15000$, giving $z(t)=-216000/(931t^2)+O(1)$. Here the motion from rest is even in time. In both experiments the
$3$ masses remain separated near time zero while the finite complex
count passes from $34$ to $32$ and back to $34$. The continuation in
\texttt{zeros\_checks.py} indeed loses $2$ zeros at the shape $4/5$
and none at a nearby shape.

\section{A divisor identity for the zeros}

Project the compact zeros to $(z,w)$ with multiplicities and divide by
$D_N$ to obtain $\nu_N$. Eliminating the last mass from the $2$
equations puts all zeros on a curve. On it we can compare the zeros
of a meromorphic function with its poles, whose positions are known.
Write $\pi=(\pi_z,\pi_w)$ for the projection of the product of the
$2$ square-root curves onto $P^1\times P^1$, before the
simultaneous sign quotient. Each factor has degree $M=2^{N-1}$. Put
\[
 H=\sum_{i<N}m_i(u_i^2v_N^2-u_N^2v_i^2)
                  \prod_{j\ne i,N}u_j^3v_j^3,\qquad
 f=\frac{F}{\prod_{j<N}u_j^3v_j}
   =m_N+\sum_{i<N}m_i\frac{u_N^3v_N}{u_i^3v_i}.
\]
Here $[H]$ denotes the divisor of the section $H$, including its
multiplicities. We take $dd^c=(i/\pi)\partial\bar\partial$, so that
$dd^c\log|z|=\delta_0$ in one variable. Define
\[
 \sigma_N=\frac1{N-1}\sum_{i<N}\delta_{a_i},\qquad
 \rho_N=\frac{9\sum_{i,j<N}\delta_{(a_i,b_j)}
                   -\sum_{i<N}\delta_{(a_i,b_i)}}{(N-1)(9N-10)}.
\]
Thus $\rho_N$ has marginals $\sigma_N,\overline{\sigma_N}$, where the bar
denotes image under complex conjugation.

\begin{center}
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\draw[gray!65,->] (0.3,0.3)--(6.2,0.3) node[right] {$a_i$};
\draw[gray!65,->] (0.3,0.3)--(0.3,6.2) node[above] {$b_j$};
\foreach \i in {1,...,5} \foreach \j in {1,...,5} {
 \ifnum\i=\j \node[magenta!74!black] at (\i,\j) {$8$};
 \else \node[blue!80!black] at (\i,\j) {$9$}; \fi}
\node[align=left,text width=8.2cm,anchor=west] at (7.4,3.2)
{The measure $\rho_N$ for $N=6$. Each pair of sites $(a_i,b_j)$ with $i,j<N$ carries the weight $9$, or $8$ when $i=j$, for a total of $(N-1)(9N-10)$. These weights will appear as the pole orders of a function along a curve, and the zeros of that function are the compact zeros.};
\end{tikzpicture}
\end{center}

\begin{prop}
For distinct sites we have
\[
 \nu_N-\rho_N=dd^c T_N,\qquad
 T_N=\frac{\pi_*(\log|f|\,[H])}{M D_N}.
\]
Each projection of $[H]$ to a projective line is finite of degree
$M^2(3N-4)/2$, with multiplicities.
\end{prop}

\begin{proof}
The bidegree of $H$ is $(3N-4,3N-4)$. On $u_i=0$, for $i<N$, its
restriction is a nonzero constant times
$v_i^2\prod_{j\ne i,N}v_j^3$, with the analogous formula on $v_i=0$.
In particular there are no vertical components. Indeed, testing on
$v_i=0$ leaves only the candidates $u_j=0$ with $j<N$, and the first
restriction excludes them. The same holds horizontally. The degree
formula follows since a hyperplane on either square-root curve has
degree $M/2$.

The polynomial identity
\[
 u_N v_N H=G\prod_{j<N}u_j^2-F\prod_{j<N}v_j^2
\]
identifies the zeros of $f$ on $[H]$ away from the coordinate divisors
with the equilibria there, including local intersection multiplicities.
This includes the points at infinity. On $[H]$ above $u_N=0$ or $v_N=0$
the denominator of $f$ is nonzero and $f=m_N$. The equilibria off the
coordinate divisors are finite by the compact count, so $f$ cannot
vanish identically on a component.

It remains to examine $u_i=v_j=0$ with $i,j<N$. For $i\ne j$ take
$s=u_i,t=v_j$ in local affine square-root coordinates. Dividing by the
nonvanishing factors, the equation of $H$ becomes
\[
 A(s,t)t^3+B(s,t)s^3+s^3t^3R(s,t)=0,\qquad
 A(0,0)=-m_i u_N^2/v_i,\quad B(0,0)=m_j v_N^2/u_j,
\]
where the displayed coefficients are evaluated at the corner. There
are $3$ smooth branches with distinct nonzero finite slopes, as seen
by substituting $t=cs$ and applying the implicit function theorem. On
each branch $f$ has a pole of order $3$ from the $i$-th summand,
whereas the $j$-th has order one. At $i=j$ the corresponding equation is
\[
 m_i(v_N^2s^2-u_N^2t^2)+s^3t^3R(s,t)=0.
\]
There are $2$ smooth branches with distinct nonzero finite slopes and
$f$ has a pole of order $4$ on each. This gives pole lengths $9$ and
$8$ respectively. Each pair $(a_i,b_j)$ has $M^2/4$ lifts before
taking the quotient. Since $M D_N=M^2(N-1)(9N-10)/4$, the normalized
pole measure is $\rho_N$. The zero measure is $\nu_N$, since each
equilibrium orbit has $M$ lifts. Applying the one-variable
Poincar\'e--Lelong formula on the normalizations of the components,
with their multiplicities, and pushing forward proves the assertion.
\end{proof}

The polynomial identity, the initial forms at the corners and the
total pole weight are verified in exact arithmetic for $2\le N\le5$
by the script \texttt{maxwell\_checks.py}, which also checks the
numbers of the fold and of the poles of the previous sections.

We use chordal distance $d$ on the sphere and the probability area
form $\omega$ with $dd^c\log d(\,\cdot\,,a)=\delta_a-\omega$. After a
common rescaling of the masses, let $L\ge 2N$ be an upper bound for
\[
 1+|a_i|,\qquad |a_i-a_j|^{-1}\ (i\ne j),\qquad m_i,\qquad m_i^{-1}.
\]
We write $\log^\pm r=\max(0,\pm\log r)$.

\begin{lem}
With $p=\pi_z$ or $\pi_w$ one has
\[
 \frac1{M D_N}\int_{[H]}\log^+|f|\,p^*\omega
       =O\left(\frac{\log L}{N}\right).
\]
Put $g_z=(\pi_z)_*(\log|f|\,[H])/(M D_N)$, the normalized sum over a
fiber, viewed as a locally integrable function. For each $i<N$ the
function
\[
 g_z(z)+\frac{\log d(z,a_i)}{N-1}
\]
extends continuously at $a_i$ with value $O((\log L)/N)$. Also
$g_z(a_N)=O((\log L)/N)$. The same statements hold for $g_w$ at the
$b_i$.
\end{lem}

\begin{proof}
Choose homogeneous representatives of unit norm on the base lines
and write $A_i=u_i^2$, $B_i=v_i^2$ in these representatives. Thus
$|A_i|=(1+|a_i|^2)^{1/2}d(z,a_i)$ and similarly for $B_i$. Put
\[
 \alpha=\min(1,\min_{i<N}|A_i|),\qquad
 \beta=\min(1,\min_{i<N}|B_i|).
\]
On $H=0$ off the corners we claim that $\alpha/\beta$ and its
reciprocal are bounded by a fixed power of $L$. It suffices to
consider $\alpha<L^{-C}\beta$ with $C$ sufficiently large. If
$|A_i|=\alpha$, separation gives $|A_j|\ge L^{-O(1)}$ for every
$j\ne i$, including $N$. Consequently
$|A_i B_N-A_N B_i|\ge |A_N B_i|/2$. In the equation
\[
 \sum_{j<N}m_j\frac{A_jB_N-A_N B_j}{u_j^3v_j^3}=0
\]
the $i$-th term has modulus at least $L^{-O(1)}\alpha^{-3/2}$,
while the sum of the others has modulus at most
$L^{O(1)}\beta^{-3/2}$. This proves the claimed bound in one
direction and symmetry gives the other.

It follows that $\log^+|f|\le O(\log L)+2\log^-\alpha$, and also
with $\beta$ in place of $\alpha$. The area of the union of $N$
chordal disks of radius $r$ is at most $\min(1,Nr^2)$. Integration
therefore gives $\int\log^-\alpha\,\omega=O(\log N)$ on the first
sphere, and similarly on the second. The projection degrees give the
first estimate.

At a corner all nonzero square-root coordinates in the affine
representatives and their reciprocals are bounded by a power of $L$.
The formulas in the preceding proof give the same bounds for the
nonzero slopes and their reciprocals, hence for the leading Laurent
coefficients of $f$ and their reciprocals in the parameter $s$.
Since $s^2=z-a_i$, summing the logarithms over the fiber gives
the stated singular part by the first marginal of $\rho_N$. The
constant remaining per sheet is $O(\log L)$, including the change to
chordal distance. After normalization the bound is $O((\log L)/N)$.
At $a_N$ use $f=m_N$. Interchanging the projections gives the same
estimates since the slopes are nonzero and finite.
\end{proof}

\section{The limit for a planar cloud}

For a probability measure $\lambda$ on the sphere set
\[
 U_\lambda(z)=\int\log d(z,y)\,d\lambda(y).
\]
The following theorem uses the empirical distribution by number of
sites, namely $\mu_N=N^{-1}\sum_{i=1}^N\delta_{a_i}$. The masses may vary with $N$.
\begin{center}
\begin{tabular}{|c|l|c|}
\hline
measure&description&space\\ \hline
$\mu_N$&the $N$ sites, with equal weights&$P^1$\\ \hline
$\sigma_N$&the sites other than the last one&$P^1$\\ \hline
$\nu_N$&the $D_N$ compact zeros, projected to $(z,w)$&$P^1\times P^1$\\ \hline
$\lambda_N$&first marginal of $\nu_N$&$P^1$\\ \hline
$\rho_N$&pairs of sites, with weights $9$ and $8$&$P^1\times P^1$\\ \hline
\end{tabular}
\end{center}
These are the probability measures which enter the statement and its
proof, the last one being the pole measure of the previous section.

\begin{thm}
Assume the sites lie in a fixed bounded disk, with
\[
 \sup_N\frac1{N^2}\sum_{i\ne j}\frac1{|a_i-a_j|}<\infty,
 \qquad
 \log\frac{\max_i m_i}{\min_i m_i}=o(N).
\]
Suppose $\mu_N$ converges weakly to $\mu$. Assume there is an open set
$\Omega\subset{\rm supp}\,\mu$ with $\mu(\Omega)=1$, on which
either $U_\mu$ is continuous or area measure is absolutely continuous
with respect to $\mu$. Then
\[
 \nu_N\ \longrightarrow\ \mu\otimes\bar\mu
\]
weakly on $P^1\times P^1$.
\end{thm}

\begin{proof}
The energy bound gives separation at least $cN^{-2}$. After rescaling
the largest mass to one we can therefore use $\log L=o(N)$.
Denote by $\lambda_N$ the first marginal of $\nu_N$. Projecting the
divisor identity gives $dd^c g_z=\lambda_N-\sigma_N$, so for a real
constant $C_N$ we have
\[
 g_z=U_{\lambda_N}-U_{\sigma_N}+C_N.
\]
Indeed the difference is harmonic on the sphere in the distributional
sense. The upper estimate for the positive part of the logarithm gives
$\int(g_z)^+\,\omega=o(1)$, hence $C_N\le o(1)$ by rotation invariance.
At $a_i$, $i<N$, the logarithmic singularity of the source measure can
be removed explicitly. The lemma gives, uniformly,
\[
 U_{\lambda_N}(a_i)+C_N=
       \frac1{N-1}\sum_{j<N,\ j\ne i}\log d(a_i,a_j)+o(1).
\]
There are no projected zeros over $a_i$ by the corner calculation.
Averaging this equality over $i<N$ bounds $C_N$ below, since the
left potential is nonpositive and the averaged logarithmic energy is
bounded by the assumed inverse-distance energy.

Pass to a subsequence on which $\lambda_N$ tends weakly to $\lambda$
and $C_N\to C$. We claim that
\[
 U_\lambda+C\ge U_\mu\qquad \mu\text{-almost everywhere}.
\]
Multiply the preceding node identity by $\psi(a_i)/(N-1)$ and sum,
where $\psi$ is any continuous function satisfying $\psi\ge0$. On the left,
truncating the logarithm from below at $-R$, passing to the limit,
then letting $R$ tend to infinity gives an upper bound on the limit
superior by $\int\psi(U_\lambda+C)\,d\mu$. On the right the limit is
$\int\psi U_\mu\,d\mu$. Indeed, for fixed $R$ the omitted diagonal
costs at most $R\|\psi\|_\infty/(N-1)$ in the truncated sum. For the
off-diagonal tail use
\[
 |\log r|\,{\bf 1}_{r<e^{-R}}\le R e^{-R}/r\qquad(R\ge1)
\]
and comparability of Euclidean and chordal distances on the disk.
The limiting measure has finite inverse-distance energy by the same
truncation argument applied first to the bounded truncations of
$1/|z-y|$. This proves the claim.

Weak convergence of probabilities on the sphere
implies $L^1(\omega)$ convergence of their logarithmic potentials. For
fixed truncation this follows from continuity, and the truncation
error in $L^1$ tends to zero uniformly in the source point by rotation
invariance. Consequently $g_z$ converges in $L^1$ to
$U_\lambda-U_\mu+C$, which is nonpositive area-almost everywhere
by the positive-part bound. If $U_\mu$ is continuous on $\Omega$,
upper semicontinuity of $U_\lambda$ extends the previous claim to
every point of $\Omega$, since each neighborhood there has positive
$\mu$ mass. Under the alternative assumption the claim already holds
area-almost everywhere there. In either case $g_z\to0$ in
$L^1(\Omega,\omega)$, and the conclusion holds for the full sequence
by subsequence compactness.

Writing $\bigl|\log |f|\bigr|=2\log^+|f|-\log|f|$ now yields
\[
 \frac1{M D_N}\int_{[H]\cap\pi_z^{-1}(\Omega)}
               \bigl|\log |f|\bigr|\,\pi_z^*\omega=o(1).
\]
The same conclusion holds for $\pi_w$ on the conjugate open set
$\Omega^*=\{\bar z:z\in\Omega\}$. For a smooth test function compactly
supported in $\Omega\times\Omega^*$ the absolute value of its pulled
back $dd^c$ on the curve is bounded by a constant times
$\pi_z^*\omega+\pi_w^*\omega$. The divisor identity thus gives
$\int\varphi\,d(\nu_N-\rho_N)\to0$ for every such test function.
The explicit measures $\rho_N$ converge to $\mu\otimes\bar\mu$.
Since this probability gives full mass to the open product, every
subsequential weak limit of $\nu_N$ agrees with it globally.
\end{proof}

\begin{cor}
On a compact time interval, suppose the boundedness and energy
hypotheses hold uniformly, the masses are fixed in time, and
$\mu_N(t)$ converges uniformly in the weak topology to a weakly
continuous family $\mu(t)$ satisfying the open-set hypothesis at each
time. Then $\nu_N(t)$ converges uniformly in the weak topology to
$\mu(t)\otimes\overline{\mu(t)}$.
\end{cor}

\begin{proof}
If uniform convergence failed, a subsequence of offending times would
converge to a time $t_0$. The theorem applied along this subsequence
with limiting site measure $\mu(t_0)$ gives a contradiction.
\end{proof}

For masses bounded above and below by positive multiples of $1/N$,
the energy assumption follows from a uniform bound on the magnitude
of the Newtonian potential energy. The corollary assumes convergence
of the sites and makes no assertion about the existence of a
continuum limit for their equations of motion.

The product law rests on the factorization of the planar squared
distance into $2$ linear factors. In space the corresponding quadratic
form is irreducible, and both the compactification and the large $N$
question require a separate study.

\section{A rate for quasi-uniform clouds}

A direct use of the mean-value inequality gives a comparison with
the empirical product measure before any limiting density is chosen.
We use the bounded Lipschitz distance $d_{\rm BL}$, testing against
functions of supremum norm and Lipschitz constant at most one for the
product chordal metric.

\begin{prop}
Let $\Omega$ be a fixed bounded Lipschitz domain in the plane, and
let all sites lie in its closure. Assume their separation is at least
$c/\sqrt N$, every point of $\Omega$ is within $C/\sqrt N$ of a site,
and $\max_i m_i/\min_i m_i\le N^A$ with fixed $c,C,A>0$. Then
\[
 d_{\rm BL}(\nu_N,\mu_N\otimes\overline{\mu_N})
       =O_{\Omega,c,C,A}\left(\left(\frac{\log N}{N}\right)^{1/3}\right)
\]
as $N\to\infty$, uniformly in the choice of sites and masses under these bounds.
\end{prop}

\begin{proof}
Take $L$ polynomial in $N$ and the Euclidean disks $B_i$ centered at
$a_i$ of radius $2C/\sqrt N$. These cover $\Omega$ with bounded
overlap and contain boundedly many sites each, by separation. On
$B_i$ the function
\[
 g_z(z)+\frac1{N-1}\sum_{j<N,\ a_j\in B_i}\log|z-a_j|
\]
is subharmonic, since its distributional Laplacian is positive or zero.
Use its subharmonic representative. At the center its value is
$O((\log N)/N)$ by the lemma and separation, also when $i=N$.
For large $N$ all the added terms are nonpositive throughout $B_i$.
The mean-value inequality thus bounds the Euclidean average of
$g_z$ on each disk below by $-O((\log N)/N)$. Summing the resulting
bounds for the negative parts, using bounded overlap and the global
positive-part bound, gives
$\int_\Omega |g_z|\,\omega=O((\log N)/N)$. Here Euclidean and spherical
area are uniformly comparable on the disks. As in the previous proof,
the estimate also holds for the normalized integral of $\bigl|\log |f|\bigr|$
against $\pi_z^*\omega$ above $\Omega$. The same argument applies to
the second projection. Hence, for smooth tests supported compactly
in the open product,
\[
 \left|\int\varphi\,d(\nu_N-\rho_N)\right|
     \le C'\frac{\log N}{N}\|\varphi\|_{C^2}.
\]

For $N^{-1/2}\le\delta\ll1$ take a smooth cutoff $0\le\chi\le1$,
compactly supported in the open product, equal to one beyond distance
$3\delta$ from its boundary inside the product, with derivatives of
orders $1$ and $2$ bounded by $O(\delta^{-1})$ and $O(\delta^{-2})$.
One obtains it by mollifying the indicator of the region at distance
greater than $2\delta$ from the boundary. The proportion of sites
within $3\delta$ of $\partial\Omega$ is $O(\delta)$, by packing
disjoint disks of radius $c/(3\sqrt N)$ in a boundary strip of area
$O(\delta)$. The marginal formulas thus give
$\int(1-\chi)\,d\rho_N=O(\delta)$. Testing with $\chi$ implies
\[
 \int(1-\chi)\,d\nu_N=O\left(\delta+\frac{\log N}{N\delta^2}\right).
\]
A bounded Lipschitz test can be mollified on the bounded coordinate
region at scale $\delta$ with uniform error $O(\delta)$. Multiplying
the smoothed test by $\chi$ gives $C^2$ norm $O(\delta^{-2})$.
The preceding $2$ estimates bound the total error by
$O(\delta+(\log N)/(N\delta^2))$. Finally $\rho_N$ differs from
$\mu_N\otimes\overline{\mu_N}$ in total variation by $O(1/N)$.
Choosing $\delta=((\log N)/N)^{1/3}$ proves the result.
\end{proof}

\section{Random sites and a random mass}

Let us spell out $2$ probabilistic consequences. In the first one
randomness is a convenient way of obtaining the required energy bound.
In the second one, a little randomness in the mass of just one body
removes the condition on the interior of the support.

\begin{thm}
Let the sites be the first $N$ terms of an independent identically
distributed sequence of law $\mu$ with bounded density in a bounded
disk. Suppose the interior of the support has full $\mu$ measure.
Then, almost surely,
\[
 \nu_N\longrightarrow\mu\otimes\bar\mu
\]
for every sequence of mass lists with subexponential mass
ratios. In particular all the masses can be equal.
\end{thm}

\begin{proof}
The empirical measures converge almost surely by the strong law applied
to a countable dense family of continuous functions. The kernel
$|a-b|^{-1}$ is integrable against $\mu\otimes\mu$, by integration in
polar coordinates. Hence the strong law for $U$-statistics of Hoeffding
\cite{Hoeffding} gives
\[
 \frac1{N^2}\sum_{i\ne j}\frac1{|a_i-a_j|}
       \longrightarrow \iint\frac{d\mu(a)d\mu(b)}{|a-b|}
\]
almost surely. The bounded density gives continuity of the logarithmic
potential by truncation, since the local integral of the absolute
logarithm over a disk of radius $r$ is $O(r^2(1+|\log r|))$ for small $r$.
The deterministic theorem now applies on an event independent of all
mass choices.
\end{proof}

For the second result take deterministic sites and use the quantity
$L$ of the logarithmic estimate for the masses before the last one is
randomized. There is no density or energy condition on the limit.

\begin{thm}
Assume $\mu_N\to\mu$ weakly on $P^1$, and $\log L=o(N)$.
Replace $m_N$ by $m_N+\varepsilon_N X$ where $X$ is uniform on $[0,1]$,
$0<\varepsilon_N\le1$ and $\log(1/\varepsilon_N)=o(N)$. Then
\[
 \nu_N\longrightarrow\mu\otimes\bar\mu
\]
almost surely. The same $X$ can be used for every $N$.
\end{thm}

\begin{proof}
The curve $H=0$ is independent of the last mass. The meromorphic
function on it becomes $f+\varepsilon_N X$. For $0<\gamma<1$ and every
$c\in\mathbb C$,
\[
 \int_0^1\exp\big(\gamma\log^-|c+\varepsilon_N x|\big)\,dx
       \le 1+\frac{2\varepsilon_N^{-\gamma}}{1-\gamma}.
\]
Indeed the singular part is largest up to this bound when the
translated interval meets zero on the real axis. Use the probability
obtained by dividing $(\pi_z^*\omega+\pi_w^*\omega)|_{[H]}$ by its
mass $M^2(3N-4)$, and let $Y_N$ be the average of
$\log^-|f+\varepsilon_N X|$ for this probability. Jensen's inequality
and integration give the same bound for $E(\exp(\gamma Y_N))$.
For any $\eta>0$ the probabilities of $Y_N>\eta N$ are summable.
Thus $Y_N/N\to0$ almost surely. The ratio $M^2(3N-4)/(MD_N)$ is
$O(1/N)$. Together with the positive-part bound, with $L$ enlarged
by a factor of at most $2$, this proves the required vanishing of the
normalized absolute logarithm over the whole curve. The divisor identity
and smooth approximation give the conclusion.
\end{proof}

For example, the sites can be equally spaced around a circle, and a
single mass can be perturbed by $e^{-\sqrt N}X$. The almost sure
conclusion for these frozen configurations uses independence of the
sites from the perturbation. If one changes a mass in an interacting
system, the later positions can depend on that same perturbation.

The $3$ versions of the product law obtained so far compare as
follows, the mass ratios being subexponential in all cases.
\begin{center}
\begin{tabular}{|l|l|l|}
\hline
sites&assumption on the limit $\mu$&conclusion\\ \hline
bounded energy&regular on an open set of full mass in its support&$\nu_N\to\mu\otimes\bar\mu$\\ \hline
independent samples&bounded density, full mass on the interior&almost surely\\ \hline
$\log L=o(N)$&none, with one random mass&almost surely\\ \hline
\end{tabular}
\end{center}
We do not know whether the condition on the interior of the support
is needed in the deterministic theorem. A test case is given by $N$
equal masses at the vertices of a regular polygon with $N$ sides,
where $\mu$ is the uniform law on a circle. By the above the product
law holds there as soon as one mass is perturbed at random, at a
subexponential scale. Without perturbation our proof would need to
know that the function $f$ is not exponentially small on a substantial
part of the curve $[H]$, and potential theory alone does not decide.
Indeed for the uniform law on a circle the inequalities obtained in
the proof hold for every rotation invariant candidate for the limit
of the first marginals.

\section{Geometry and light satellites}

Take $2$ independent samples $A,B$ of the limiting site distribution
in the plane. What does our result mean in the original coordinates?
Let $J$ be counterclockwise rotation through a right angle. Identify
a point of $\mathbb C^2$ with a pair of real vectors by writing
$(x,y)=P+iQ$, with $P,Q\in\mathbb R^2$.

\begin{prop}
Suppose $\nu_N\to\mu\otimes\bar\mu$ with $\mu$ a probability on the
finite plane. The fraction of zeros at infinity tends to zero.
For a uniformly chosen finite zero with its multiplicity and sheet,
the limiting joint law of $(P,Q)$ is the law of
\[
 \left(\frac{A+B}{2},\frac{J(B-A)}{2}\right)
\]
for independent $A,B$ of law $\mu$.
\end{prop}

\begin{proof}
The limit gives zero mass to the closed set at infinity. On the finite
chart the inverse transformation is continuous and gives
$x=(A+\bar B)/2$ and $y=(A-\bar B)/(2i)$. Separating real and imaginary
parts gives the result.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[thick,gray!70] (0,0)--(4.4,1.2);
\draw[blue!80!black,->,very thick] (2.2,.6)--(1.6,2.8);
\draw[gray] (2.49,.679)--(2.411,.969)--(2.121,.89);
\fill[magenta!75!black] (0,0) circle(2.2pt) node[above left] {$A$};
\fill[magenta!75!black] (4.4,1.2) circle(2.2pt) node[above right] {$B$};
\fill (2.2,.6) circle(1.9pt) node[below] {$P$};
\node[blue!80!black] at (1.45,1.72) {$Q$};
\node[align=left,text width=7.1cm,anchor=west] at (5.5,1.45)
{The real part is a midpoint. The imaginary part is perpendicular to the segment joining the samples and has half its length. Exchanging the samples gives the conjugate zero.};
\end{tikzpicture}
\end{center}

Thus for a diffuse cloud the proportion of zeros on the physical
plane tends to zero. More precisely, counting finite zeros with
multiplicities, we have
\[
 \lim_{\delta\downarrow0}\limsup_{N\to\infty}
 \frac1{D_N}\#\{ |Q|\le\delta\}=0
\]
whenever $\mu$ has no atoms. This follows by the closed-set inequality
and $\mathbb{P}(A=B)=0$. A statement about
this proportion gives little information on the much smaller count of
physical equilibria.

Here is a second way to see the origin of the ordered pairs. Suppose
one body has mass $1$, and $N-1$ satellites have masses
$\varepsilon c_i$. This time we take the small-mass limit
at fixed $N$ first.

\begin{prop}
Fix the sites, take the heavy body at $a_N$, and let $\varepsilon>0$
be small enough. For any $2$ distinct satellite indices $i,j<N$,
exactly $9\cdot 2^{N-3}$ zeros approach $(a_i,b_j)$ as
$\varepsilon\to0$, with $z-a_i$ and $w-b_j$ of order
$\varepsilon^{2/3}$. For any satellite index $i<N$, exactly $2^N$
zeros approach $(a_i,b_i)$, with $z-a_i$ and $w-b_i$ of order
$\varepsilon^{1/2}$, and exactly one of them is physical. All these
zeros are simple, and there are no others. In particular the zeros
near pairs of distinct satellites form a fraction $1-8/(9N-10)$ of
the total.
\end{prop}

\begin{proof}
On the $2$ square-root curves at the corner $u_i=v_j=0$ put
$u_i=\varepsilon^{1/3}S$ and $v_j=\varepsilon^{1/3}T$.
Divide $F,G$ by the full products of the respective denominators off
the corner. On compact sets with $ST\ne0$ the $2$ equations tend to
\[
 \frac{1}{u_N^3v_N}+\frac{c_i}{S^3v_i}=0,\qquad
 \frac{1}{u_Nv_N^3}+\frac{c_j}{u_j T^3}=0,
\]
with all unscaled coordinates evaluated at the corner. The other
satellite terms are $O(\varepsilon^{2/3})$ or smaller. These independent
cubics give $9$ simple solutions by the implicit function theorem in
$\varepsilon^{1/3}$. Each corner has $M^2/4$ lifts and the group acts
freely on the perturbed zeros. The count is $9M/4$ per ordered pair.

At a diagonal corner $u_i=v_i=0$ put instead
$u_i=\varepsilon^{1/4}S$ and $v_i=\varepsilon^{1/4}T$. The limiting
equations are now
\[
 \frac{1}{u_N^3v_N}+\frac{c_i}{S^3T}=0,\qquad
 \frac{1}{u_Nv_N^3}+\frac{c_i}{ST^3}=0,
\]
and the other satellite terms are $O(\varepsilon)$. Dividing gives
$S^2/T^2=u_N^2/v_N^2$, and each of the $2$ values of $S/T$ leaves $4$
values of $T$. These $8$ solutions are simple, since the Jacobian of
$(S,T)\to(S^3T,ST^3)$ is $8S^3T^3$. With $M^2/4$ lifts and a free
action on the perturbed zeros, the count is $2M$ per satellite. Now
\[
 (N-1)(N-2)\frac{9M}4+(N-1)2M=\frac M4(N-1)(9N-10)=D_N,
\]
so all zeros have been found. A physical zero has $v_k=\bar u_k$ for
all $k$. With $T=\bar S$ the limiting equations at the diagonal corner
reduce to $S^2=-\sqrt{c_i}\,u_N^2$. This is one of the $8$ solutions, up
to the sign of $(S,T)$, which does not change the zero. It is real, hence
so is the nearby simple zero, and no other solution has $T=\bar S$.
\end{proof}

The physical zero near the satellite $i$ is thus close to the point
\[
 a_i-\sqrt{\varepsilon c_i}\,(a_i-a_N),
\]
between the satellite and the heavy body, where their attractions
balance. The script \texttt{zeros\_checks.py} recovers the numbers
$9\cdot2^{N-3}$ and $2^N$ for $N=4$ and satellite masses of order
$10^{-6}$.

In particular one can take $\varepsilon=\varepsilon_N$ sufficiently
small that these branches are within $1/N$ of their limiting pairs.
If the satellite distributions converge to $\mu$, this proves the
product law directly in this regime. The conclusion holds uniformly
on a compact interval for each fixed $N$ of the limiting problem
provided the trajectories at $\varepsilon=0$ stay separated. Indeed
the heavy body then moves freely and the satellites follow independent
Kepler motions relative to it. Continuous dependence of the Newtonian
solutions and the implicit function theorem on finitely many time
charts give the required uniform choice of $\varepsilon_N$.

The small-mass construction also gives paths in a cloud whose shape
changes with time. We give an explicit scale so that the time interval
can be fixed before passing to the limit. The different angular speeds
of circular Kepler orbits provide the motion.

\begin{thm}
Place a body of mass $1$ at rest at the origin. Place $N-1$ satellites
of mass $N^{-5}$ at points $p_j$ of the annulus $1\le |p|\le 2$, with
initial velocity $ip_j/|p_j|^{3/2}$. Assume that the radii $|p_j|$ are
pairwise distinct, differing by at least $c/N$ for a fixed $c>0$, and
that the empirical satellite laws converge to $\mu$. On each fixed interval $I=[-T,T]$ the full Newtonian
motion is collision-free for all sufficiently large $N$. Put
\[
 K_t(p)=p\exp(it/|p|^{3/2}).
\]
The empirical law of continuously followed complex zero paths converges
weakly in $C(I,P^1\times P^1)$ to the law of
\[
 t\to (K_t(A),\overline{K_t(B)}),
\]
where $A,B$ are independent with law $\mu$. Any continuous enumeration
respecting multiplicities gives this limit.
\end{thm}

\begin{proof}
Use $0,K_t(p_j)$ as reference paths. They solve the equations with
zero satellite masses. As long as each position differs from its
reference by at most $c/(4N)$, the satellite separations are at least
$c/(2N)$ and the distances to the heavy body are bounded below by
$1/2$ for large $N$. The combined acceleration due to satellites on
any one body is therefore $O(N^{-5}N^3)=O(N^{-2})$. The force from
the heavy body is uniformly Lipschitz in the position errors on this
region. Gronwall's inequality in the maximum norm for positions and
velocities gives errors $O_T(N^{-2})$, closing the estimate by
continuation in both time directions.

Fix distinct satellite indices $i,j$ and put $\varepsilon=N^{-5}$.
On a lift of $(a_i(t),b_j(t))$, denote the nonvanishing coordinates
there by a superscript $0$. Choose continuous cube roots satisfying
\[
 S_0^3=-\frac{(u_N^0)^3v_N^0}{v_i^0},\qquad
 T_0^3=-\frac{u_N^0(v_N^0)^3}{u_j^0}.
\]
Both moduli are bounded below by a positive constant and above by
$C N^{1/6}$. In the local equations used in the previous proof set
$u_i=\varepsilon^{1/3}S_0 s$ and $v_j=\varepsilon^{1/3}T_0 t'$, where
$t'$ is a spatial parameter. On fixed small disks about any $2$
cube roots of unity the base coordinates differ from the corner by
$O(N^{-3})$. The other nonvanishing square roots vary by relative
$O(N^{-2})$ since their squares have modulus at least $c' /N$ there.

Divide each equation by its heavy-body term at the corner. The $2$
expressions are then $1-s^{-3}+o(1)$ and $1-(t')^{-3}+o(1)$ uniformly.
Indeed all satellite indices other than $i,j$ contribute in total
$O(\varepsilon N^3)$, while the $j$ term in the first equation and
the $i$ term in the second are $O(\varepsilon^{2/3}N^{3/2})$.
The estimates also hold on slightly larger disks. Each product of
disks contains one simple zero for large $N$, by invariance of the
local degree under a small holomorphic perturbation. The limiting
zero has multiplicity one, and holomorphic local multiplicities are
positive. All choices of signs and roots can be continued along $I$.

Consequently, for each ordered pair, $9M/4$ paths stay uniformly
within $O_T(N^{-2})$ of the path $(K_t(p_i),\overline{K_t(p_j)})$. The different
corner neighborhoods are disjoint and these branches are simple.
The remaining fraction is $8/(9N-10)$. The ordered-pair empirical
measure with the diagonal omitted converges to $\mu\otimes\mu$.
Applying the continuous Kepler path map to this measure proves the
claim, since the comparison paths range over a compact set.
\end{proof}

For example, take $|p_j|=1+j/N$ and initial arguments
$\pi\{j\sqrt{2}\}$, where braces denote fractional parts. Uniform
distribution of the irrational rotation on each macroscopic block
of indices gives the product of uniform radius on $[1,2]$ and uniform
angle on $[0,\pi]$. This half-annulus shears immediately. Here the
satellites carry asymptotically all the counting measure and a vanishing
fraction of the total mass.

\begin{center}
\begin{tikzpicture}[x=.7cm,y=.7cm,font=\small]
\foreach \t/\dx in {0/0,2/5.2} {
 \draw[gray!65] (\dx,0) circle (1) (\dx,0) circle (2);
 \fill (\dx,0) circle (2.2pt);
 \foreach \j in {1,...,60} {
  \pgfmathsetmacro{\r}{1+\j/60}
  \pgfmathsetmacro{\f}{\j*1.41421356-floor(\j*1.41421356)}
  \pgfmathsetmacro{\an}{180*\f+57.2958*\t/(\r^1.5)}
  \fill[magenta!74!black] (\dx,0) ++(\an:\r) circle (1.3pt);}}
\node[align=left,text width=6.6cm,anchor=west] at (8.4,0)
{The example with $60$ satellites, at the times $0$ and $2$. The inner satellites turn faster. A typical complex zero follows $2$ satellites chosen independently, one for each coordinate.};
\end{tikzpicture}
\end{center}
\section{A Newtonian disk and its zeros}

The uniform-in-time theorem starts from information on the sites.
Here we produce the sites themselves as exact solutions of the
$N$-body problem. This yields a law on entire paths, keeping the
choice of zero consistent at different times.

We use the classical disk with density proportional to $\sqrt{R^2-r^2}$
inside the rim $r=R$, called the Maclaurin disk. For the disk dynamics see Hansen \cite{Hansen}.
Quadratic confinement and power-law interactions also occur in the
work of Carrillo and Huang \cite{CH} and in related Riesz problems of
Chafa\"i, Saff and Womersley \cite{CSW}. We include a direct argument
for our normalization.

For $N$ equal masses $1/N$ let $p_1,\ldots,p_N$ minimize
\[
 E_N(p)=\frac{1}{N^2}\sum_{i<j}\frac1{|p_i-p_j|}
                  +\frac1{2N}\sum_i|p_i|^2
\]
over the plane. Such a minimizer exists by confinement and divergence
at collisions. The positive interaction term is used to select initial
data. Differentiating gives the attractive force identity
\[
 \frac1N\sum_{j\ne i}\frac{p_j-p_i}{|p_j-p_i|^3}=-p_i .
\]
Thus every minimizer is a central configuration.

\begin{lem}
All minimizers lie in a fixed disk independent of $N$. Their empirical
measures converge to the probability $\mu_*$ of planar density
\[
 \rho_*(p)=\frac{3}{2\pi R^3}\sqrt{(R^2-|p|^2)_+},
 \qquad R^3=\frac{3\pi}{4},
\]
and their normalized inverse-distance energies are bounded uniformly.
\end{lem}

\begin{proof}
Keeping the other sites fixed, $p_i$ minimizes
$|x|^2/2+N^{-1}\sum_{j\ne i}|x-p_j|^{-1}$. Its value is bounded by the
average over the unit disk, uniformly in the other positions, since
the singularity is integrable there and the kernel is bounded outside
a unit neighborhood of its pole. This bounds both $|p_i|$ and the
normalized energy.

For a probability $\eta$ define the continuous problem by
\[
 E(\eta)=\frac12\iint\frac{d\eta(p)d\eta(q)}{|p-q|}
                       +\frac12\int |p|^2\,d\eta(p).
\]
We first verify the minimizing property of $\mu_*$. Put
$c=3/(2\pi R^3)$, so that polar integration gives total mass one.
At a point $x$ of radius $r$, polar coordinates centered at $x$ cancel
the kernel with the area factor. Combining opposite rays into a line,
we integrate a semicircle on each chord. This gives
\[
 V(x)=\int\frac{d\mu_*(p)}{|x-p|}
 =\frac{c\pi}{4}\int_0^{2\pi}(R^2-r^2\sin^2\theta)_+\,d\theta
 \ \ge\ \frac{c\pi^2 R^2}{2}-\frac{c\pi^2}{4}r^2.
\]
There is equality for $r\le R$. Since $c\pi^2/4=1/2$, the sum
$V(x)+|x|^2/2$ attains its minimum throughout the disk.

For completeness the interaction energy of $\tau=\eta-\mu_*$ is
strictly positive for $\tau\ne0$ if $E(\eta)$ is finite. Indeed,
\[
 \frac1{|p-q|}=\frac1{\sqrt\pi}
      \int_0^\infty t^{-1/2}e^{-t|p-q|^2}\,dt .
\]
The cross integral is finite by boundedness of $V$, so the signed
calculation is justified by absolute integrability. Each Gaussian
energy is strictly positive by Fourier inversion, since the Fourier
transform of a Gaussian is positive and the Fourier transform of
a nonzero finite measure cannot vanish identically. Expanding
$E(\eta)-E(\mu_*)$ now gives half this energy plus
$\int(V+|p|^2/2)\,d\tau\ge0$. This proves uniqueness of the minimizer.

Finally, evaluating $E_N$ on independent samples of $\mu_*$ and taking
expectations gives $\limsup\min E_N\le E(\mu_*)$. Along any subsequence
with empirical limit $\eta$, truncate the interaction at height $K$.
Reinserting the diagonal costs $K/(2N)$. Weak convergence followed by
$K\to\infty$ thus gives $\liminf\min E_N\ge E(\eta)$ along that
subsequence. Compactness and uniqueness finish the proof.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=2.5cm,y=1.5cm,font=\small]
\draw[gray!65,->] (0,0)--(1.8,0) node[right] {$|p|$};
\draw[gray!65,->] (0,0)--(0,1.3);
\draw[very thick,magenta!74!black] plot[domain=0:1.33,samples=70] (\x,{sqrt(1-(\x/1.3307)^2)}) -- (1.3307,0);
\draw[gray!65] (1.3307,0)--(1.3307,-0.08) node[below] {$R$};
\draw[gray!65] (0,1)--(-0.05,1) node[left] {$\rho_*(0)$};
\node[align=left,text width=7.8cm,anchor=west] at (2.3,0.6)
{The radial profile of the limiting density $\rho_*$. It is the shadow of a homogeneous ball of radius $R\simeq1.33$ on a plane, and it vanishes like a square root at the rim.};
\end{tikzpicture}
\end{center}

Multiplication by a nonzero complex number rotates and dilates the
plane. It gives a natural transport of every zero, even a multiple one.
A central configuration moved by such a similarity $h(t)$ stays a
solution of Newton's equations precisely when $h$ solves the Kepler
problem in the plane. Each body then describes a conic, and the cloud
keeps its shape. These are the homographic motions of the configuration.

\begin{thm}
Let $I$ be a compact real interval and let $h:I\to\mathbb C-\{0\}$
satisfy $\ddot h=-h/|h|^3$. For any minimizing configurations as above,
the motions $a_i(t)=h(t)p_i$ solve Newton's equations with masses $1/N$.
Transport each zero of the minimizing configuration by
$(z,w)\to(h(t)z,\overline{h(t)}w)$, retaining multiplicities.
The empirical laws of the $D_N$ paths converge weakly on
$C(I,P^1\times P^1)$ to the law of
\[
 t\to(h(t)A,\overline{h(t)B}),
\]
where $A,B$ are independent of law $\mu_*$.
\end{thm}

\begin{proof}
The force at $h p_i$ is $-h p_i/|h|^3$ by the central configuration
identity. The given transport multiplies each distance by $|h|$,
preserving the equations. It extends to the projective charts and
preserves the intersection multiplicities, since we can scale $u$
and $v$ locally in affine representatives by square roots of $h$
and $\bar h$, respectively.

The preceding lemma and the deterministic product theorem give
$\nu_N\to\mu_*\otimes\bar\mu_*$ for the minimizing configurations.
The map sending a point of the compact product of spheres to its path
under the given transport is continuous for the uniform metric, by
compactness of $I$ and $\min_I|h|>0$. Pushforward proves the assertion.
\end{proof}

For $h(t)=e^{it}$ the disk rotates. Although every single-time limit
is the same, the entire path remembers the angular velocity. A second
choice is
\[
 h(t)=\left(1+\frac{3t}{\sqrt2}\right)^{2/3},\qquad t>-\sqrt2/3.
\]
This gives an expanding disk, and time reversal gives a contracting
one up to collision. These examples apply to exact inverse-square
forces at every $N$.

In these examples the cloud keeps its shape, and in the annulus of
the previous section the satellites are light. For moving clouds of
comparable masses which change shape, we do not know under which
hypotheses the law of a continued zero converges on paths to that of
$(A(t),\overline{B(t)})$, for $2$ independent limiting body paths.
Even a uniform limit at individual times does not identify this joint
law. Correlations at $2$ times require a choice of continuation, and
we will see in the last section that zeros can exchange their roles
when a body passes near a balance point of the others.

\section{Exchanging the physical zeros}

Over the complexified sites every zero can be carried to every other
one. A loop of real configurations is more constrained. Its permutation
commutes with conjugation, and a physical zero stays physical as long
as it is simple. Can such a loop exchange $2$ physical zeros? The
Jacobian matrix of the physical field has trace $\sum_im_i/r_i^3>0$, so
it never vanishes. Thus the standard local picture of an exchange, with
$2$ nondegenerate critical points turning around an umbilic, is not
available. We show that $3$ bodies nevertheless suffice.

Take $2$ bodies of masses $m_1,m_2$ on the horizontal axis, at the
points $-d_1$ and $d_2$, where $d_1,d_2>0$ and $m_1/d_1^2=m_2/d_2^2$.
Their field vanishes only at the origin, where its derivative is
$\kappa\,{\rm diag}(2,-1)$ with $\kappa=m_1/d_1^3+m_2/d_2^3$, by the
formula used for the fold. Add a third body of mass
$\varepsilon=\kappa\delta^3$ at the point $\delta\gamma$, with
$\gamma\in\mathbb R^2$, and look for zeros of the form
$\delta(\gamma+\eta)$. After division by $\kappa\delta$ the equation is
\[
 \big(2(\gamma_x+\eta_x),-(\gamma_y+\eta_y)\big)
      =\frac{\eta}{|\eta|^3}+O(\delta),
\]
with an error which is uniform, together with its derivatives, on
compact sets of pairs $(\gamma,\eta)$ with $\eta\ne0$. At $\delta=0$
we can solve for $\gamma$, obtaining $\gamma=\Phi(\eta)$ where
\[
 \Phi(\eta)=\left(\eta_x\Big(\frac1{2|\eta|^3}-1\Big),
            -\eta_y\Big(\frac1{|\eta|^3}+1\Big)\right).
\]
So in this tidal model the zeros attached to a position $\gamma$ of the
light body are the preimages of $\gamma$ under an explicit map of the
punctured plane.

\begin{lem}
The map $\Phi$ is proper, and its critical values lie in the $2$
rectangles given by $|\gamma_x|<1$ and $1<|\gamma_y|<5/2$. Every other
point has exactly $2$ preimages. Those of the origin are
$(\pm2^{-1/3},0)$, and those of $(0,3)$ and of $(0,-3)$ lie on the
vertical axis.
\end{lem}

\begin{proof}
Clearly $|\Phi(\eta)|\to\infty$ when $\eta$ tends to $0$ or to infinity.
Put $t=|\eta|^{-3}$ and let $\theta$ be the polar angle of $\eta$. A
direct computation gives
\[
 \det D\Phi=1+t^2+t\Big(2-\frac92\sin^2\theta\Big).
\]
At a critical point $t+1/t=\frac92\sin^2\theta-2\le\frac52$, so
$\frac12\le t\le2$ and $\sin^2\theta\ge\frac89$. There
$|\gamma_y|=|\sin\theta|\,(t+1)t^{-1/3}$, and $(t+1)t^{-1/3}$ increases
from $\frac32\,2^{1/3}$ to $3\cdot2^{-1/3}$ on this interval. Hence
$2^{5/6}\le|\gamma_y|\le3\cdot2^{-1/3}$, while
$|\gamma_x|=|\cos\theta|\,t^{-1/3}|t/2-1|\le2^{1/3}/4$.

The complement of the rectangles is connected and consists of regular
values. By properness the number of preimages is constant there. On
the horizontal axis $\gamma_y=0$ forces $\eta_y=0$, and the equation
$\eta_x(|\eta_x|^{-3}/2-1)=\gamma_x$ has one solution of each sign by
monotonicity. For $\gamma=0$ these are $\pm2^{-1/3}$. Finally let
$\gamma=(0,\pm3)$. If $\eta_x\ne0$ then $t=2$, and
$|\gamma_y|=3|\eta_y|\le3\cdot2^{-1/3}<3$, which is impossible.
\end{proof}

The lemma leaves room for more zeros inside the rectangles only. On
the vertical axis one checks in the same way that there are $4$ zeros
exactly when $3\cdot2^{-2/3}<|\gamma_y|<3\cdot2^{-1/3}$, that is, for
$|\gamma_y|$ between $1.89$ and $2.38$ approximately. The script
\texttt{exchange\_loop.py} draws the curve of critical values. It
bounds $2$ small islands, each with $3$ cusps, contained in
$|\gamma_x|<0.22$ and $1.83<|\gamma_y|<2.39$.

\begin{center}
\begin{tikzpicture}[x=.74cm,y=.74cm,font=\small]
\draw[gray!65,->] (-3.9,0)--(4.1,0) node[right] {$\gamma_x$};
\draw[gray!65,->] (0,-3.1)--(0,3.9) node[above] {$\gamma_y$};
\fill[blue!80!black] plot coordinates {(-0.167,1.886) (-0.153,1.906) (-0.141,1.925) (-0.129,1.945) (-0.118,1.966) (-0.107,1.987) (-0.098,2.008) (-0.088,2.029) (-0.079,2.050) (-0.070,2.072) (-0.062,2.094) (-0.054,2.116) (-0.047,2.138) (-0.040,2.161) (-0.034,2.183) (-0.028,2.206) (-0.022,2.228) (-0.017,2.251) (-0.013,2.274) (-0.009,2.297) (-0.005,2.320) (-0.003,2.343) (-0.001,2.367) (-0.000,2.381) (0.000,2.372) (0.002,2.349) (0.005,2.326) (0.008,2.303) (0.012,2.280) (0.016,2.257) (0.021,2.234) (0.027,2.211) (0.032,2.188) (0.039,2.166) (0.045,2.144) (0.053,2.121) (0.060,2.099) (0.068,2.077) (0.077,2.055) (0.086,2.034) (0.095,2.013) (0.105,1.991) (0.116,1.970) (0.127,1.950) (0.138,1.930) (0.150,1.910) (0.167,1.886) (0.177,1.871) (0.192,1.853) (0.208,1.836) (0.211,1.834) (0.194,1.844) (0.173,1.855) (0.152,1.864) (0.129,1.871) (0.107,1.877) (0.084,1.882) (0.061,1.886) (0.038,1.888) (0.014,1.890) (-0.009,1.890) (-0.032,1.889) (-0.055,1.887) (-0.079,1.883) (-0.101,1.879) (-0.124,1.873) (-0.146,1.866) (-0.168,1.857) (-0.189,1.847) (-0.209,1.835) (-0.211,1.834) (-0.195,1.849) (-0.180,1.867)} -- cycle;
\fill[blue!80!black] plot coordinates {(-0.167,-1.886) (-0.153,-1.906) (-0.141,-1.925) (-0.129,-1.945) (-0.118,-1.966) (-0.107,-1.987) (-0.098,-2.008) (-0.088,-2.029) (-0.079,-2.050) (-0.070,-2.072) (-0.062,-2.094) (-0.054,-2.116) (-0.047,-2.138) (-0.040,-2.161) (-0.034,-2.183) (-0.028,-2.206) (-0.022,-2.228) (-0.017,-2.251) (-0.013,-2.274) (-0.009,-2.297) (-0.005,-2.320) (-0.003,-2.343) (-0.001,-2.367) (-0.000,-2.381) (0.000,-2.372) (0.002,-2.349) (0.005,-2.326) (0.008,-2.303) (0.012,-2.280) (0.016,-2.257) (0.021,-2.234) (0.027,-2.211) (0.032,-2.188) (0.039,-2.166) (0.045,-2.144) (0.053,-2.121) (0.060,-2.099) (0.068,-2.077) (0.077,-2.055) (0.086,-2.034) (0.095,-2.013) (0.105,-1.991) (0.116,-1.970) (0.127,-1.950) (0.138,-1.930) (0.150,-1.910) (0.167,-1.886) (0.177,-1.871) (0.192,-1.853) (0.208,-1.836) (0.211,-1.834) (0.194,-1.844) (0.173,-1.855) (0.152,-1.864) (0.129,-1.871) (0.107,-1.877) (0.084,-1.882) (0.061,-1.886) (0.038,-1.888) (0.014,-1.890) (-0.009,-1.890) (-0.032,-1.889) (-0.055,-1.887) (-0.079,-1.883) (-0.101,-1.879) (-0.124,-1.873) (-0.146,-1.866) (-0.168,-1.857) (-0.189,-1.847) (-0.209,-1.835) (-0.211,-1.834) (-0.195,-1.849) (-0.180,-1.867)} -- cycle;
\draw[very thick,magenta!74!black] (0,0)--(3,0) arc (0:180:3)--cycle;
\draw[very thick,magenta!74!black,->] (1.4,0)--(1.6,0);
\draw[very thick,magenta!74!black,->] (0.1,3)--(-0.1,3);
\draw[very thick,magenta!74!black,->] (-1.6,0)--(-1.4,0);
\fill (0,0) circle (1.7pt);
\fill[brown!70!black] (0.794,0) circle (1.7pt) (-0.794,0) circle (1.7pt);
\node[blue!80!black] at (0.95,2.1) {$4$};
\node[blue!80!black] at (0.95,-2.1) {$4$};
\node at (2.05,1.1) {$2$};
\node[align=left,text width=6.2cm,anchor=west] at (4.9,0.5)
{Positions $\gamma$ of the light body in the tidal model. The $2$ islands carry $4$ zeros, with $2$ zeros elsewhere. When the light body follows the half disk from the origin, the zeros starting at the $2$ brown points, drawn relative to the light body, are exchanged.};
\end{tikzpicture}
\end{center}

\begin{thm}
Let the masses $m_1,m_2$ be placed as above. For $\varepsilon$
small enough, let a third body of mass $\varepsilon=\kappa\delta^3$
describe the boundary of the half disk $|a_3|\le3\delta$,
${\rm Im}\,a_3\ge0$, starting from the origin. At each point of this
loop the $3$ bodies have exactly $2$ physical zeros, both simple, and
continuation along the loop exchanges them. Along the circle
$|a_3|=3\delta$ each of the $2$ physical zeros returns to itself.
\end{thm}

\begin{proof}
We begin with the model. Let $\Gamma$ be the boundary of the half
disk $|\gamma|\le3$, $\gamma_y\ge0$. By the lemma each point of
$\Gamma$ has $2$ preimages, at which $\Phi$ is a local diffeomorphism.
Let $\rho(x,y)=(-x,y)$. Then $\Phi\rho=\rho\Phi$, and $\rho$ maps
$\Gamma$ to itself. Follow the preimages along the right half of
$\Gamma$, from the origin to $Q=(0,3)$. This gives a bijection $\beta$
from $\Phi^{-1}(0)$ to $\Phi^{-1}(Q)$. Along the left half, from the
origin to $Q$, we obtain $\rho\beta\rho=\beta\rho$, because $\rho$
fixes the points of $\Phi^{-1}(Q)$, which lie on the vertical axis.
The permutation of $\Phi^{-1}(0)$ along $\Gamma$ is therefore
$(\beta\rho)^{-1}\beta=\rho$, which exchanges the points
$(\pm2^{-1/3},0)$. The same argument on the circle $|\gamma|=3$, cut
at $(0,3)$ and $(0,-3)$, gives the identity, since now $\rho$ fixes
all the preimages at both ends.

We now compare with $3$ bodies, for $\gamma$ in the compact set
$|\gamma|\le3$. A zero of the field lies in the convex hull of the
bodies, here a triangle within $3\delta$ of the segment joining
the heavy bodies. Near this segment the field $E$ of the heavy pair
satisfies $c|p|\le|E(p)|$ with $c>0$, since it vanishes only at the
origin, with invertible derivative, and is large near the bodies. At a
zero $p=\delta(\gamma+\eta)$ we have $|E(p)|=\kappa\delta/|\eta|^2$.
Thus $c|\gamma+\eta||\eta|^2\le\kappa$, which bounds $|\eta|$ above.
Then $|E(p)|=O(\delta)$, which bounds $|\eta|$ below. So all zeros
have $\eta$ in a fixed compact annulus, where the scaled equation
converges to the model together with its derivatives. For $\gamma$ on
$\Gamma$ or on the circle the model has $2$ nondegenerate zeros,
depending continuously on $\gamma$. For $\delta$ small enough the scaled
field therefore has exactly one zero near each of them, nondegenerate,
and no other zero in the annulus. The continuation follows that of the
model.
\end{proof}

In the script, the exchange is observed for masses $1,2,10^{-6}$, and
the number of physical zeros along the loop is recomputed from the
$34$ complex zeros. A loop of triangles can thus exchange $2$ physical
zeros, by passing between the islands. More generally, in the model,
the same symmetry argument applies below the horizontal axis. So for
a closed path of $\gamma$ which avoids the $2$ rectangles of the
lemma, the $2$ zeros are exchanged exactly when the winding numbers
of the path around the $2$ rectangles have an odd sum.

\section{Permutations along periodic orbits}

We now let the bodies move. After a period of a periodic orbit the
compact zeros are permuted, as soon as they stay simple, and we can
ask what this permutation is, in particular on the physical zeros.
There is first an obstruction, which covers many classical periodic
orbits.

\begin{prop}
Consider a periodic, collision-free planar Newtonian motion of $N$
bodies such that $a_i(-t)=\sigma a_i(t)$ for all $i$ and $t$,
where $\sigma$ is the reflection in a line, or the identity. If the
physical zeros are simple at all times, each of them returns to itself
after a period.
\end{prop}

\begin{proof}
Let $T$ be the period. If $p(t)$ is a continuous branch of physical
zeros then so is $\sigma p(-t)$. For a reflection, the bodies lie on
its line at the times $0$ and $T/2$, since $a_i(T/2)=a_i(-T/2)$. At a
collinear configuration every physical zero lies on the line, because
the normal component of the field at a point at height $y$ is
$-y\sum_im_i/r_i^3$. Hence $p(0)$ and $p(T/2)$ are fixed by $\sigma$.
The branches $p(t)$ and $\sigma p(-t)$ agree at time $0$, so they
coincide by simplicity. Then $p(-T/2)=\sigma p(T/2)=p(T/2)$, and the
interval from $-T/2$ to $T/2$ is a period. For the identity the
relation $p(-t)=p(t)$ gives the same conclusion at once.
\end{proof}

When $\sigma$ is the identity the bodies stop at time $0$ and retrace
their paths, and the argument applies to every simple compact zero.
When bodies of equal masses may be permuted, exchanges appear for a
trivial reason. For instance $3$ collinear bodies of masses $m,m',m$
in rigid rotation about the middle one generate a field whose period
is half a turn, after which the $2$ physical zeros are exchanged.

The proposition does not cover a time reversal which permutes bodies
of equal masses, and this leaves room for a true exchange, with all
bodies back at their places. Take $2$ bodies of mass $1/2$ at distance
$1$, in uniform circular motion of period $2\pi$, and a light body. In
the frame of the pair, and in the limit where the light mass vanishes,
which is the restricted problem \cite{Sz}, the reflection in the
perpendicular bisector of the pair combined with time reversal
preserves the equations of motion. So an orbit which meets the
bisector twice at right angles is periodic. The script
\texttt{exchange\_orbit.py} starts from the midpoint of the pair,
along its axis, and tunes the speed so that the next crossing of the
bisector is perpendicular. It finds the initial speed $1.2572682$, a
second crossing at height $-2.0915$ and the period $T=8.229535$. The
orbit stays at distance at least $0.063$ from the heavy bodies.

\begin{center}
\begin{tikzpicture}[x=1.15cm,y=1.15cm,font=\small]
\draw[gray!65,->] (-2.25,0)--(2.35,0);
\draw[gray!65,dashed] (0,-2.35)--(0,0.95);
\draw[very thick,magenta!74!black] plot coordinates {(0.000,0.000) (0.086,-0.006) (0.170,-0.021) (0.206,-0.030) (0.215,-0.033) (0.224,-0.035) (0.234,-0.038) (0.244,-0.040) (0.251,-0.042) (0.254,-0.043) (0.265,-0.046) (0.275,-0.049) (0.286,-0.052) (0.298,-0.055) (0.309,-0.058) (0.321,-0.061) (0.334,-0.064) (0.347,-0.067) (0.360,-0.070) (0.375,-0.073) (0.390,-0.075) (0.405,-0.077) (0.416,-0.078) (0.422,-0.079) (0.440,-0.079) (0.459,-0.078) (0.479,-0.076) (0.500,-0.070) (0.521,-0.061) (0.541,-0.048) (0.557,-0.031) (0.567,-0.019) (0.571,-0.013) (0.580,0.006) (0.588,0.025) (0.593,0.043) (0.595,0.054) (0.596,0.060) (0.599,0.076) (0.601,0.092) (0.602,0.107) (0.603,0.121) (0.604,0.135) (0.604,0.139) (0.604,0.148) (0.604,0.161) (0.604,0.173) (0.604,0.185) (0.604,0.196) (0.604,0.208) (0.604,0.219) (0.604,0.222) (0.604,0.229) (0.603,0.239) (0.603,0.249) (0.603,0.259) (0.603,0.269) (0.603,0.278) (0.604,0.308) (0.609,0.390) (0.625,0.473) (0.656,0.551) (0.705,0.621) (0.767,0.675) (0.842,0.713) (0.923,0.734) (1.008,0.739) (1.091,0.729) (1.172,0.708) (1.252,0.676) (1.324,0.637) (1.394,0.588) (1.458,0.534) (1.518,0.475) (1.571,0.411) (1.621,0.341) (1.664,0.270) (1.703,0.195) (1.735,0.118) (1.763,0.038) (1.786,-0.042) (1.803,-0.125) (1.816,-0.210) (1.823,-0.294) (1.826,-0.376) (1.823,-0.462) (1.817,-0.546) (1.805,-0.629) (1.789,-0.710) (1.769,-0.794) (1.744,-0.874) (1.716,-0.953) (1.683,-1.031) (1.647,-1.105) (1.607,-1.180) (1.564,-1.251) (1.517,-1.320) (1.465,-1.390) (1.411,-1.455) (1.354,-1.518) (1.297,-1.575) (1.234,-1.633) (1.168,-1.687) (1.103,-1.737) (1.032,-1.786) (0.962,-1.829) (0.887,-1.872) (0.813,-1.909) (0.737,-1.943) (0.659,-1.974) (0.577,-2.002) (0.497,-2.025) (0.416,-2.046) (0.334,-2.062) (0.251,-2.075) (0.168,-2.084) (0.084,-2.090) (-0.000,-2.092) (-0.003,-2.092) (-0.087,-2.090) (-0.171,-2.084) (-0.254,-2.074) (-0.337,-2.061) (-0.419,-2.045) (-0.500,-2.025) (-0.580,-2.001) (-0.662,-1.972) (-0.740,-1.941) (-0.816,-1.907) (-0.890,-1.870) (-0.965,-1.828) (-1.035,-1.784) (-1.106,-1.735) (-1.171,-1.685) (-1.237,-1.630) (-1.299,-1.573) (-1.357,-1.515) (-1.413,-1.453) (-1.467,-1.388) (-1.519,-1.318) (-1.565,-1.248) (-1.608,-1.178) (-1.649,-1.102) (-1.684,-1.028) (-1.717,-0.950) (-1.745,-0.871) (-1.770,-0.791) (-1.790,-0.707) (-1.805,-0.626) (-1.817,-0.542) (-1.824,-0.459) (-1.826,-0.373) (-1.823,-0.291) (-1.816,-0.207) (-1.803,-0.122) (-1.785,-0.040) (-1.762,0.041) (-1.734,0.121) (-1.701,0.197) (-1.663,0.272) (-1.620,0.343) (-1.570,0.413) (-1.516,0.477) (-1.457,0.536) (-1.392,0.590) (-1.322,0.638) (-1.250,0.677) (-1.170,0.709) (-1.090,0.730) (-1.006,0.739) (-0.921,0.734) (-0.841,0.713) (-0.766,0.674) (-0.703,0.619) (-0.655,0.549) (-0.625,0.471) (-0.609,0.388) (-0.604,0.305) (-0.603,0.281) (-0.603,0.272) (-0.603,0.263) (-0.603,0.253) (-0.603,0.243) (-0.603,0.233) (-0.604,0.222) (-0.604,0.219) (-0.604,0.211) (-0.604,0.200) (-0.604,0.189) (-0.604,0.177) (-0.604,0.165) (-0.604,0.152) (-0.604,0.139) (-0.604,0.135) (-0.603,0.126) (-0.602,0.112) (-0.601,0.097) (-0.600,0.082) (-0.597,0.066) (-0.594,0.049) (-0.589,0.031) (-0.583,0.012) (-0.574,-0.007) (-0.562,-0.025) (-0.547,-0.043) (-0.528,-0.057) (-0.507,-0.067) (-0.493,-0.072) (-0.486,-0.074) (-0.466,-0.078) (-0.446,-0.079) (-0.428,-0.079) (-0.411,-0.078) (-0.395,-0.076) (-0.379,-0.074) (-0.365,-0.071) (-0.351,-0.068) (-0.338,-0.065) (-0.330,-0.063) (-0.325,-0.062) (-0.313,-0.059) (-0.301,-0.056) (-0.290,-0.053) (-0.279,-0.050) (-0.268,-0.047) (-0.258,-0.044) (-0.247,-0.041) (-0.237,-0.039) (-0.228,-0.036) (-0.218,-0.033) (-0.209,-0.031) (-0.167,-0.021) (-0.084,-0.005) (0.000,0.000)};
\draw[very thick,magenta!74!black,->] (0.15,0)--(0.33,0);
\draw[very thick,magenta!74!black,->] (1.491,-1.356)--(1.471,-1.382);
\draw[very thick,magenta!74!black,->] (-1.491,-1.356)--(-1.511,-1.329);
\fill (-0.5,0) circle (2.4pt) (0.5,0) circle (2.4pt);
\fill[blue!80!black] (0,0) circle (1.6pt);
\node[align=left,text width=6.6cm,anchor=west] at (2.75,-0.75)
{The orbit of the light body in the frame of the $2$ heavy bodies, which are the black dots. It leaves the midpoint along the axis, passes close to a heavy body, and comes back after crossing the dashed bisector far below. At the scale of this picture the $2$ islands are hidden in the blue dot.};
\end{tikzpicture}
\end{center}

Here $\kappa=8$, so for a light mass $\varepsilon$ the islands lie on
the bisector at heights close to $\pm2.1\,\delta$, with
$\delta=(\varepsilon/8)^{1/3}$. The orbit passes between them at the
midpoint, and its other crossing of the bisector is far below. Its
winding numbers around the upper and lower islands are $0$ and $-1$.
So the $2$ physical zeros should be exchanged after one period. The
script confirms this for $\varepsilon=10^{-6}$. With the heavy pair
kept on its circle, each of the $2$ zeros arrives at the initial
position of the other. For the $3$ bodies moving under Newton's law
from the same initial data, the light body is back after the time $T$
within $0.09\,\delta$ of the midpoint of the pair, and again each zero
has taken the place of the other.

What happens is simple. Far from the midpoint one zero sits near the
balance point of the pair, and the other accompanies the light body.
When the light body passes between the islands, the $2$ zeros exchange
these roles.

This is a numerical observation. The orbit comes from a transversal
zero of a shooting function, and the motion of the $3$ bodies with
$\varepsilon=10^{-6}$ is only approximately periodic. The problem of
$3$ bodies with $2$ equal masses has the same time reversal, so the
orbit should persist for small $\varepsilon$ as a motion which is
periodic in a rotating frame. We did not carry out this continuation.
We also do not know an example with comparable masses, or one which
is periodic in a fixed frame.

For comparable masses, an interesting case is the figure-eight orbit
of $3$ equal masses of Moore \cite{Moore} and Chenciner and Montgomery
\cite{CM}. After a third of the period $T$ the bodies are permuted
cyclically, so the field has period $T/3$. There are no zeros at
infinity for $3$ equal masses. The script \texttt{figure\_eight.py}
integrates the motion from the initial data of \cite{Simo} and follows
the $34$ zeros numerically. They stay simple, and $8$ of them are real
at all times, meaning that $w=\bar z$, with $2$ on each choice of
signs of the distances. The permutations of the $34$ zeros have the
following numbers of cycles.
\begin{center}
\begin{tabular}{|l|c|c|c|c|}
\hline
length of the cycle&$1$&$2$&$3$&$6$\\ \hline
after the time $T/3$&$2$&$4$&$4$&$2$\\ \hline
after the period $T$&$14$&$10$&$0$&$0$\\ \hline
\end{tabular}
\end{center}
After the time $T/3$ the fixed points are the physical zeros, and the
other $6$ real zeros form $2$ of the cycles of length $3$. After the
full period all the real zeros are fixed. So a periodic orbit can
permute the complex zeros in a nontrivial way, while returning each
real zero to its place.

We do not know which permutations of the compact zeros can occur
after a period. Over independent complexified sites the monodromy is
transitive, which suggests studying first the closed paths of real
sites, where the permutation commutes with conjugation.

\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\bibitem{AK} A. Albouy and V. Kaloshin, Finiteness of central configurations of five bodies in the plane, \emph{Ann. of Math.} \textbf{176} (2012), 535--588.
\bibitem{ABK} P. Arathoon, G. Ball and M.D. Kvalheim, The Maxwell conjecture is false, arXiv:2607.27197 (2026).
\bibitem{CH} J.A. Carrillo and Y. Huang, Explicit equilibrium solutions for the aggregation equation with power-law potentials, \emph{Kinet. Relat. Models} \textbf{10} (2017), 171--192.
\bibitem{CSW} D. Chafa\"i, E.B. Saff and R.S. Womersley, On the solution of a Riesz equilibrium problem and integral identities for special functions, \emph{J. Math. Anal. Appl.} \textbf{515} (2022), 126367.
\bibitem{CPPR} S. Chatterjee, R. Peled, Y. Peres and D. Romik, Gravitational allocation to Poisson points, \emph{Ann. of Math.} \textbf{172} (2010), 617--671.
\bibitem{CM} A. Chenciner and R. Montgomery, A remarkable periodic solution of the three-body problem in the case of equal masses, \emph{Ann. of Math.} \textbf{152} (2000), 881--901.
\bibitem{EFO} H. Edelsbrunner, C.D. Fillmore and G. Oliveira, Counting equilibria of the electrostatic potential, \emph{Proc. Lond. Math. Soc.} \textbf{132} (2026), e70163.
\bibitem{EPS} A. Enciso and D. Peralta-Salas, The finiteness conjecture for equilibria of electric fields generated by point charges of one sign, arXiv:2609.03965 (2026).
\bibitem{GNNS} A. Gabrielov, D. Novikov, T. Novikov and B. Shapiro, From 12 to 6: sharpening the three-charge bound in Maxwell's problem, arXiv:2607.28785 (2026).
\bibitem{GNS} A. Gabrielov, D. Novikov and B. Shapiro, Mystery of point charges, \emph{Proc. London Math. Soc.} \textbf{95} (2007), 443--472.
\bibitem{Hansen} D. Hansen, Motion and gravitational radiation of a binary system consisting of an oscillating and rotating coplanar dusty disk and a point-like object, arXiv:gr-qc/0501071 (2005).
\bibitem{Hoeffding} W. Hoeffding, The strong law of large numbers for $U$-statistics, Institute of Statistics, University of North Carolina, Mimeograph Series \textbf{302} (1961).
\bibitem{Kab} Z. Kabluchko, Critical points of random polynomials with independent identically distributed roots, \emph{Proc. Amer. Math. Soc.} \textbf{143} (2015), 695--702.
\bibitem{Kil} K. Killian, A remark on Maxwell's conjecture for planar charges, \emph{Complex Var. Elliptic Equ.} \textbf{54} (2009), 1073--1078.
\bibitem{LT} T.L. Lee and Y.L. Tsai, Nine equilibrium points of four point charges on the plane, \emph{Appl. Math. Lett.} \textbf{132} (2022), 108207.
\bibitem{Moore} C. Moore, Braids in classical dynamics, \emph{Phys. Rev. Lett.} \textbf{70} (1993), 3675--3679.
\bibitem{Simo} C. Sim\'o, Dynamical properties of the figure eight solution of the three-body problem, \emph{Contemp. Math.} \textbf{292} (2002), 209--228.
\bibitem{Sz} V. Szebehely, Theory of orbits, Academic Press (1967).
\bibitem{Tsai1} Y.L. Tsai, Special cases of three point charges, \emph{Nonlinearity} \textbf{24} (2011), 3299--3321.
\bibitem{Tsai2} Y.L. Tsai, Maxwell's conjecture on three point charges with equal magnitudes, \emph{Phys. D} \textbf{309} (2015), 86--98.
\bibitem{UY} A.Y. Uteshev and M.V. Yashina, On Maxwell's conjecture for Coulomb potential generated by point charges, \emph{Lecture Notes in Comput. Sci.} \textbf{9570} (2016), 68--80.
\bibitem{Zol} V. Zolotov, Upper bounds for the number of isolated critical points via Thom-Milnor theorem, arXiv:2307.00312 (2023).
\end{thebibliography}
\end{document}